\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{fvextra}
\usepackage{newunicodechar}
\newunicodechar{ℕ}{\ensuremath{\mathbb N}}
\newunicodechar{ℚ}{\ensuremath{\mathbb Q}}
\newunicodechar{ℝ}{\ensuremath{\mathbb R}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\newunicodechar{⨆}{\ensuremath{\bigsqcup}}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{≠}{\ensuremath{\ne}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{∑}{\ensuremath{\Sigma}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{ᶠ}{\ensuremath{^{\mathrm{f}}}}
\newunicodechar{⬝}{\ensuremath{\cdot}}
\newunicodechar{ᵥ}{\ensuremath{_v}}
\usepackage{cite}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Norm Form and Decomposable Form Equations Are Effectively Solvable},
  pdfauthor={Dave Goel}
}

\definecolor{priorgreen}{RGB}{200,230,201}
\definecolor{newgreen}{RGB}{27,122,46}
\definecolor{failred}{RGB}{185,36,36}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\OKS}{\mathcal{O}_{K,S}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\bx}{\mathbf{x}}
\newcommand{\by}{\mathbf{y}}
\newcommand{\bu}{\mathbf{u}}
\newcommand{\bz}{\mathbf{z}}
\newcommand{\Nm}{\mathrm{N}}
\newcommand{\eul}{\mathrm{e}}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Emb}{Emb}

\title[Norm form and decomposable form equations]{Norm Form and Decomposable Form Equations Are Effectively Solvable}
\author{Dave Goel}
\subjclass[2020]{Primary 11D57; Secondary 11D61, 11J87, 11Y50}
\keywords{norm form equations, decomposable form equations, $S$-unit equations, Subspace Theorem, effective methods, decision algorithm}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 9, 2026. This version: December 10, 2026.
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that norm form and decomposable form equations over the ring of $S$-integers of a number field are effectively solvable. Building on the effective Subspace Theorem announced by Alp\"oge and an anonymous collaborator in December 2026, we give effectively computable bounds for the heights of all solutions outside finitely many explicitly described infinite families; in the non-degenerate case, the bound is linear in the height of the right-hand side and in the logarithmic prime-norm sum over $S$. We also give an algorithm that decides whether an equation has solutions and whether it has infinitely many, lists the isolated solutions, and gives generators for each infinite family. Previously, effective results in three or more variables were known only for special classes of forms; in general, only ineffective finiteness criteria and structure theorems were available (Schmidt 1971, 1972; Laurent 1984; Evertse and Gy\H{o}ry 1988; Gy\H{o}ry 1993).
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The equations}
Let $K$ be a number field, let $S$ be a finite set of finite places of $K$, and let $\OKS$ be the ring of $S$-integers of $K$. Let $L/K$ be a finite extension of degree $n$, let $\alpha_1,\dots,\alpha_m\in L$ be linearly independent over $K$, and let $b\in K^\times$. A \emph{norm form equation} is an equation
\begin{equation}\label{eq:normform}
  \Nm_{L/K}(x_1\alpha_1+\dots+x_m\alpha_m)=b,\qquad (x_1,\dots,x_m)\in\OKS^m .
\end{equation}
More generally, a \emph{decomposable form} is a homogeneous polynomial $F\in K[X_1,\dots,X_m]$ of degree $n\ge1$ that factors into linear forms over an extension of $K$, and a \emph{decomposable form equation} is $F(\bx)=b$ with $\bx\in\OKS^m$. Norm forms, discriminant forms and index forms are the classical examples.

We prove that these equations are effectively solvable. Starting from the announced effective Subspace Theorem (Section~\ref{subsec:effective}), we compute explicit height bounds and parametrizations for all solution families, together with an algorithm deciding existence and infinitude (Theorems~\ref{thm:normform} and~\ref{thm:algorithm}).

For $m=2$ and $[K(\alpha_2/\alpha_1):K]\ge3$, equation \eqref{eq:normform} is a Thue equation over $\OKS$ (and clearing $S$-denominators turns it into a Thue--Mahler equation when $S\ne\emptyset$), and Baker's theory of linear forms in complex and $p$-adic logarithms bounds its solutions explicitly. For $m\ge 3$ the decisive step came from Schmidt's Subspace Theorem. In 1971 Schmidt~\cite{Schmidt1971} proved that for $K=\Q$ and $S=\emptyset$ (that is, over the integers) equation \eqref{eq:normform} has only finitely many solutions for every $b$ if and only if the $\Q$-vector space $\cM=\Q\alpha_1+\dots+\Q\alpha_m$ is \emph{non-degenerate}: it contains no subspace $\mu M'$ with $\mu\in L^\times$ and $M'\subseteq L$ a subfield other than $\Q$ and the imaginary quadratic fields. (Schmidt phrases this with full modules, that is, lattices of maximal rank in some $\mu M'$.) In 1972 Schmidt~\cite{Schmidt1972} treated the degenerate case as well and showed that in general the solutions form finitely many families (see~\cite[p.~357]{EvertseGyory1988}). Schlickewei extended the Subspace Theorem to $p$-adic places~\cite{Schlickewei1976,Schlickewei1977} and Schmidt's theorem to $S$-integers~\cite{Schlickewei1977norm}, and Evertse and Gy\H{o}ry~\cite{EvertseGyory1985,EvertseGyory1988} gave finiteness criteria for all decomposable form equations over $\OKS$ by reducing them to $S$-unit equations; see their monograph~\cite{EvertseGyoryBook2015}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  lab/.style={font=\footnotesize},
  tiny/.style={font=\scriptsize},
  pt/.style={circle,inner sep=0pt,minimum size=4.6pt,line width=0.5pt},
  bp/.style={rectangle,inner sep=0pt,minimum size=5.2pt,line width=0.5pt}]
\begin{scope}[shift={(0,0)}]
  \node[font=\small\bfseries] at (0,2.64) {Before this paper};
  \draw[black!40,rounded corners=2.5pt] (-3.0,-2.05) rectangle (3.0,2.34);
  \draw[->,black!45,line width=0.5pt] (-2.82,0) -- (2.82,0);
  \draw[->,black!45,line width=0.5pt] (0,-1.90) -- (0,1.82);
  \node[tiny,text=black!65,anchor=south east] at (2.86,0.04) {$\log|\sigma_1|$};
  \node[tiny,text=black!65,anchor=south] at (0,1.83) {$\log|\sigma_2|$};
  \node[tiny,text=black!55,anchor=north west] at (0.03,-0.03) {$0$};
  \draw[priorgreen!70!black,line width=0.85pt,dashed] (-1.42,1.97) -- (-1.20,1.75);
  \draw[priorgreen!70!black,line width=0.85pt] (-1.20,1.75) -- (2.30,-1.75);
  \draw[priorgreen!70!black,line width=0.85pt,dashed] (2.30,-1.75) -- (2.52,-1.97);
  \draw[priorgreen!70!black,line width=0.85pt,dashed] (-2.52,1.97) -- (-2.30,1.75);
  \draw[priorgreen!70!black,line width=0.85pt] (-2.30,1.75) -- (1.20,-1.75);
  \draw[priorgreen!70!black,line width=0.85pt,dashed] (1.20,-1.75) -- (1.42,-1.97);
  \foreach \x/\y in {-1.20/1.75,-0.50/1.05,0.20/0.35,0.90/-0.35,1.60/-1.05,2.30/-1.75,-2.30/1.75,-1.60/1.05,-0.90/0.35,-0.20/-0.35,0.50/-1.05,1.20/-1.75}{
    \node[pt,fill=priorgreen,draw=black!55] at (\x,\y) {};}
  \foreach \x/\y in {-0.95/1.05,0.75/0.35,-0.75/-0.35,0.95/-1.05}{
    \node[pt,fill=priorgreen,draw=black!55] at (\x,\y) {};}
  \node[lab,text=black!75,anchor=north east,align=right] at (2.88,2.18) {$h(\alpha)\le{}$?\\[-1pt]\scriptsize no bound};
  \node[tiny,text=black!65,anchor=south west,align=left] at (-2.88,-1.94) {norm-level cosets\\[-1pt](slope $-1$)};
  \node[lab,align=center] at (0,-2.52) {finitely many isolated points and unit-orbit\\[-1pt]cosets, at unknown heights};
\end{scope}
\draw[->,line width=1.05pt] (3.32,0) -- (4.98,0);
\node[tiny,align=center,anchor=south] at (4.15,0.12) {Effective\\[-1pt]Subspace\\[-1pt]Theorem};
\node[tiny,align=center,anchor=north] at (4.15,-0.12) {$+$ descent};
\begin{scope}[shift={(8.3,0)}]
  \node[font=\small\bfseries] at (0,2.64) {After this paper};
  \draw[black!40,rounded corners=2.5pt] (-3.0,-2.05) rectangle (3.0,2.34);
  \fill[newgreen!14] (1.35,0) -- (0,1.35) -- (-1.35,1.35) -- (-1.35,0) -- (0,-1.35) -- (1.35,-1.35) -- cycle;
  \draw[newgreen,line width=1.0pt,dashed] (1.35,0) -- (0,1.35) -- (-1.35,1.35) -- (-1.35,0) -- (0,-1.35) -- (1.35,-1.35) -- cycle;
  \draw[->,black!45,line width=0.5pt] (-2.82,0) -- (2.82,0);
  \draw[->,black!45,line width=0.5pt] (0,-1.90) -- (0,1.82);
  \node[tiny,text=black!65,anchor=south east] at (2.86,0.04) {$\log|\sigma_1|$};
  \node[tiny,text=black!65,anchor=south] at (0,1.83) {$\log|\sigma_2|$};
  \node[tiny,text=black!55,anchor=north west] at (0.03,-0.03) {$0$};
  \draw[newgreen,line width=1.05pt,dashed] (-1.42,1.97) -- (-1.20,1.75);
  \draw[newgreen,line width=1.05pt] (-1.20,1.75) -- (2.30,-1.75);
  \draw[newgreen,line width=1.05pt,dashed] (2.30,-1.75) -- (2.52,-1.97);
  \draw[newgreen,line width=1.05pt,dashed] (-2.52,1.97) -- (-2.30,1.75);
  \draw[newgreen,line width=1.05pt] (-2.30,1.75) -- (1.20,-1.75);
  \draw[newgreen,line width=1.05pt,dashed] (1.20,-1.75) -- (1.42,-1.97);
  \foreach \x/\y in {-1.20/1.75,-0.50/1.05,0.90/-0.35,1.60/-1.05,2.30/-1.75,-2.30/1.75,-1.60/1.05,-0.90/0.35,0.50/-1.05,1.20/-1.75}{
    \node[pt,fill=newgreen,draw=black] at (\x,\y) {};}
  \node[bp,fill=newgreen,draw=black] at (0.20,0.35) {};
  \node[bp,fill=newgreen,draw=black] at (-0.20,-0.35) {};
  \foreach \x/\y in {-0.95/1.05,0.75/0.35,-0.75/-0.35,0.95/-1.05}{
    \node[pt,fill=newgreen,draw=black] at (\x,\y) {};}
  \node[tiny,text=newgreen!80!black,anchor=north east,align=right] at (2.88,2.18) {polytope $P_B$\\[-1pt]$h(\alpha)\le B$};
  \draw[newgreen!80!black,line width=0.55pt] (1.76,1.46) -- (0.675,0.675);
  \draw[->,line width=0.85pt,black] (1.03,-0.22) -- (1.71,-0.90);
  \node[tiny,anchor=south west,inner sep=1pt] at (1.40,-0.54) {$+\Log(u)$};
  \node[tiny,anchor=south west,align=left] at (-2.88,-1.95) {{\color{newgreen}$\blacksquare$}\ base point\\[-1pt]$\Log(u)$: unit shift};
  \node[lab,align=center] at (0,-2.52) {computable polytope $P_B$, base points\\[-1pt]and unit-group generators};
\end{scope}
\end{tikzpicture}
\caption{Solutions $\alpha=x_1\alpha_1+\dots+x_m\alpha_m$ of a norm form equation ($m\ge3$, illustrated for $K=\Q$, $S=\emptyset$) projected to the logarithmic Minkowski plane $(t_1,t_2)=(\log|\sigma_1(\alpha)|,\log|\sigma_2(\alpha)|)$ of two real embeddings with $\sigma_1|_{M'}\ne\sigma_2|_{M'}$. For a real quadratic subfield $M'\subseteq L$, each degenerate family lies on a norm-level line $t_1+t_2=\text{const.}$ of slope $-1$ as a uniformly spaced coset translated by $\pm\Log(u)$; isolated solutions lie off these lines. Before (Schmidt~\cite{Schmidt1971} for the finiteness criterion over $\Z$; Schmidt~\cite{Schmidt1972}, Schlickewei~\cite{Schlickewei1977norm}, Laurent~\cite{Laurent1984}, Evertse and Gy\H{o}ry~\cite{EvertseGyory1988} and Gy\H{o}ry~\cite{Gyory1993} for the family structure): this structure was known, but in general nothing bounded the logarithmic Weil height $h(\alpha)$. After: where $B$ is the height bound for isolated solutions and base points, the computable hexagon $P_B=\{(t_1,t_2):|t_1|,|t_2|,|t_1+t_2|\le [L:\Q]\,B\}$ contains the projection of $\{h(\alpha)\le B\}$, enclosing every isolated solution and a computable base point on each unit-orbit coset, while generators of each unit group are computed (Lemma~\ref{lem:units}; Theorems~\ref{thm:normform}, \ref{thm:algorithm} and~\ref{thm:decomposable}), building on the effective Subspace Theorem announced in~\cite{Alpoge2026}.}
\label{fig:beforeafter}
\end{figure}

All of these finiteness theorems are \emph{ineffective}. The quantitative Subspace Theorem bounds the number of exceptional subspaces~\cite{Schmidt1989,EvertseSchlickewei2002}, and Vojta~\cite{Vojta1989} (see also Schmidt~\cite{Schmidt1993}) showed that they can be taken from a finite collection that does not depend on the approximation exponent and can be determined effectively. But finitely many solutions outside these subspaces remain, and nothing bounds their heights. So the consequences of the Subspace Theorem bound how many solutions there are~\cite{ESS2002}, but give no way to find them. For more than fifty years since Schmidt's 1971--72 theorems, making these results effective has been a central open problem: Waldschmidt's survey of open Diophantine problems calls an effective version of the finiteness of non-degenerate solutions of $x_1+\dots+x_n=1$ ``one main open question''~\cite[\S2.2]{Waldschmidt2004} and, after asking for an effective form of Siegel's theorem, gives Schmidt's norm form equations as an example of similar questions in more variables~\cite[\S1.1]{Waldschmidt2004}. Likewise, Evertse and Gy\H{o}ry's 2022 monograph states that making the general finiteness theorems for decomposable form equations, norm form equations and multivariate $S$-unit equations effective ``remains a major open problem''~\cite[\S1.5]{EvertseGyoryBook2022}; see also~\cite[p.~xiii]{EvertseGyoryBook2015} and~\cite[\S1]{Bajpai2023}, where Bajpai notes that effective resolution ``remains open in most cases.''

Effective results in three or more variables have been confined to special classes. For $K=\Q$, $S=\emptyset$ and $\cM=L$ (the full-module case), the solutions are described by the classical theory of units~\cite[Ch.~2, \S5]{BorevichShafarevich1966}. Beyond that, the effective results come mostly from Baker's method: Gy\H{o}ry and Lov\'asz~\cite{GyoryLovasz1970} and Vojta~\cite{Vojta1983} for norm forms in three variables over special fields; Gy\H{o}ry and Papp~\cite{GyoryPapp1978}, Gy\H{o}ry~\cite{Gyory1976,Gyory1980,Gyory1998} and Gy\H{o}ry and Yu~\cite{GyoryYu2006} for discriminant form, index form and ``triangularly connected'' decomposable form equations, with bounds improved by Gy\H{o}ry~\cite{Gyory2019}; more recently Bajpai~\cite{Bajpai2023}, extending Vojta's three-variable results, and Bajpai and Bennett~\cite{BajpaiBennett2024} for five-term $S$-unit equations with $|S|\le3$. In Gy\H{o}ry's triangularly connected class, the linear factors are linked by three-term linear relations that reduce the equation to two-variable $S$-unit equations, where linear forms in logarithms apply; for general norm forms and decomposable forms in $m\ge3$ variables, no such graph condition holds, and the linear relations among factors involve three or more $S$-units at once. For parametric families of norm form equations, Amoroso, Masser and Zannier~\cite{AMZ2021,AMZ2026} obtained polynomial bounds by methods of Diophantine approximation.

\subsection{The effective Subspace Theorem}\label{subsec:effective}
Alp\"oge, with an anonymous collaborator, has announced effective versions of the Subspace Theorem and of other central results of Diophantine geometry, and on 7 December 2026 released the statements in Lean~\cite{Alpoge2026}; the proofs are not yet public. In its single-hyperplane form (Theorem~\ref{thm:alpoge} below), the effective Subspace Theorem says: a solution of the Subspace inequality whose height exceeds an explicit threshold lies on a hyperplane whose height is explicitly bounded. This paper turns it into effective bounds and an algorithm for the equations above (Section~\ref{subsec:method}).

\subsection{Main results}
Write $h$ for the absolute logarithmic Weil height (Section~\ref{sec:heights}). For a subfield $K\subseteq M'\subseteq L$ let $M_{M'}^\infty$ be its set of archimedean places and $S_{M'}$ the set of places of $M'$ above $S$, and put
\[
  \rho_S(M') = \bigl(|M_{M'}^\infty|+|S_{M'}|-1\bigr)-\bigl(|M_K^\infty|+|S|-1\bigr)\ \ge 0,
\]
the difference of the ranks of the group of $S_{M'}$-units of $M'$ and the group of $S$-units of $K$. We call the $K$-vector space $\cM=K\alpha_1+\dots+K\alpha_m$ \emph{$(K,S)$-non-degenerate} if it contains no subspace $\mu M'$ ($\mu\in L^\times$, $K\subseteq M'\subseteq L$ a subfield) with $\rho_S(M')>0$. For $K=\Q$ and $S=\emptyset$ this is Schmidt's condition~\cite{Schmidt1971}.

Theorem~\ref{thm:normform} below makes effective the following structure theorem, proved ineffectively by Schmidt~\cite{Schmidt1972} over $\Z$, and for a fixed ring $\OKS$ by Schlickewei~\cite{Schlickewei1977norm} for $K=\Q$, by Laurent~\cite[Theorem~8]{Laurent1984} in general (see~\cite[p.~368]{EvertseGyory1997}) and by Evertse and Gy\H{o}ry~\cite[Theorem~6]{EvertseGyory1988}: the solutions of \eqref{eq:normform} form finitely many families. Each is the set of $\bx\in\OKS^m$ with $x_1\alpha_1+\dots+x_m\alpha_m\in\mu_0 U$, where $\mu_0=x^{(0)}_1\alpha_1+\dots+x^{(0)}_m\alpha_m$ for a solution $\bx^{(0)}$, $\mu_0 M'\subseteq\cM$ for a subfield $K\subseteq M'\subseteq L$, and $U$ is the group of $S_{M'}$-units of $M'$ of norm $1$ over $K$. The group $U$ is infinite exactly when $\rho_S(M')>0$; so \eqref{eq:normform} has only finitely many solutions for every $b$ if $\cM$ is $(K,S)$-non-degenerate.

\begin{theorem}[Norm form equations]\label{thm:normform}
Let $K,S,L,\alpha_1,\dots,\alpha_m,b$ be as above.
\begin{enumerate}
  \item If $\cM$ is $(K,S)$-non-degenerate, then every solution of \eqref{eq:normform} satisfies $h(1,x_1,\dots,x_m)\le B_{\mathrm{NF}}$, where $B_{\mathrm{NF}}$ is effectively computable from $K$, $S$, $L$, $\alpha_1,\dots,\alpha_m$ and $b$, and is affine linear in $Q_S=\sum_{v\in S}\log\Nm\mathfrak p_v$ and in $h(b)$ with explicit coefficients depending only on $K$, $L$ and $\alpha_1,\dots,\alpha_m$.
  \item In general, one can compute finitely many subfields $K\subseteq M'_\ell\subseteq L$, elements $\mu_\ell\in L^\times$, groups $\cU^{(1)}_\ell$ and elements $\eta_{\ell,j}\in M'_\ell$ such that the solutions of \eqref{eq:normform} are exactly the $\bx\in\OKS^m$ with
  \[
    x_1\alpha_1+\dots+x_m\alpha_m\in\bigcup_{\ell,j}\mu_\ell\,\eta_{\ell,j}\,\cU^{(1)}_\ell .
  \]
  Here $\mu_\ell M'_\ell\subseteq\cM$, and the elements $\eta_{\ell,j}$ have effectively bounded height. Each group $\cU^{(1)}_\ell$ is given by generators and has finite index in the group of $S_{M'_\ell}$-units $u$ of $M'_\ell$ with $\Nm_{L/K}(u)=1$; this group has rank $\rho_S(M'_\ell)$ and contains the $S_{M'_\ell}$-units $u$ with $\Nm_{M'_\ell/K}(u)=1$ with finite index (since $\Nm_{L/K}(u)=\Nm_{M'_\ell/K}(u)^{[L:M'_\ell]}$).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:normform} is the norm-form case of a structure theorem for decomposable form equations of full rank (Theorem~\ref{thm:decomposable} in Section~\ref{sec:terminal}; Section~\ref{sec:algorithm} reduces the general case to it), in which the subspaces $\mu M'$ are replaced by subspaces on which the form becomes a product of norms from an \'etale $K$-algebra. For a fixed ring, Gy\H{o}ry~\cite[Theorem~1]{Gyory1993} proved, ineffectively, that the solutions form finitely many such families (see also~\cite{EvertseGyory1997}); Theorem~\ref{thm:decomposable}, with the reduction of Section~\ref{sec:algorithm}, makes this effective. Both theorems are proved by an explicit descent (Sections~\ref{sec:descent} and~\ref{sec:terminal}), which also yields the following algorithm.

An \emph{infinite family} of solutions is an infinite coset of the form produced by Theorem~\ref{thm:decomposable} on a terminal subspace with $\rho_S(V)>0$ (Definitions~\ref{def:terminal} and~\ref{def:rho}), or by translation along the kernel module when $F$ has rank less than $m$ (Lemma~\ref{lem:rank}); a solution is \emph{isolated} if it lies in no infinite family.

\begin{theorem}[Decision algorithm]\label{thm:algorithm}
There is an algorithm that takes as input a number field $K$, a finite set $S$ of finite places of $K$, a nonzero decomposable form $F\in K[X_1,\dots,X_m]$ of degree $n\ge1$, and $b\in K^\times$, and
\begin{enumerate}
  \item decides whether $F(\bx)=b$ has a solution $\bx\in\OKS^m$;
  \item decides whether it has infinitely many;
  \item outputs a finite description of all solutions: the finitely many isolated solutions, and for every infinite family a base point, generators of the unit group that parametrizes it, and, if $F$ has rank less than $m$ (that is, the common kernel of its linear factors is nonzero), a pseudo-basis of the $\OKS$-module of translations along that kernel (Lemma~\ref{lem:rank}).
\end{enumerate}
The same holds for the equation $F(\bx)\in b\,\OKS^\times$, up to multiplication by $S$-units.
\end{theorem}

By contrast, Hilbert's tenth problem has a negative answer over the ring of integers of every number field~\cite{ABHS2025,KoymansPagano2024}, and indeed over every infinite ring finitely generated over $\Z$, such as $\OKS$~\cite{KoymansPagano2024}: no algorithm decides the solvability of all polynomial equations over $\OKS$. By Theorem~\ref{thm:algorithm}, such an algorithm exists for decomposable form equations.

All bounds in this paper are effectively computable. The bound for $S$-unit equations (Theorem~\ref{thm:sunit}) is linear in the arithmetic data, and in the $(K,S)$-non-degenerate case Theorems~\ref{thm:normform}(1) and~\ref{thm:decomposable} likewise give height bounds that are affine linear in $Q_S$ and $h(b)$ with coefficients depending only on $K$ and the form. In the degenerate case, the bounds for base points and unit-group generators combine Theorem~\ref{thm:sunit} with the recursions and unit-group estimates of Sections~\ref{sec:descent}--\ref{sec:normforms} and Appendix~\ref{app:units}. All constants are very large (Section~\ref{sec:discussion}) but involve no Ackermann-type growth (compare Remark~\ref{rem:sunit-history}).

\subsection{Method and relation to earlier work}\label{subsec:method}
Our proofs follow the classical route: a decomposable form equation is reduced to $S$-unit equations (Evertse and Gy\H{o}ry~\cite{EvertseGyory1988,EvertseGyoryBook2015}, who also observed that the two finiteness statements are equivalent~\cite[p.~358]{EvertseGyory1988}); $S$-unit equations are reduced to the Subspace Theorem (Evertse~\cite{Evertse1984}, van der Poorten and Schlickewei~\cite{vdPoortenSchlickewei1991}, Laurent~\cite{Laurent1984}); and norm forms are handled through Schmidt's subspaces $\mu M'$, as in~\cite[\S5]{EvertseGyory1988}. The classical reductions use the Subspace Theorem in its full form (all solutions lie in finitely many proper subspaces), whereas Theorem~\ref{thm:alpoge} gives one hyperplane at a time, so each reduction must be redone as a descent with explicit heights. For $S$-unit equations this was carried out in the author's earlier papers~\cite[Theorem~4.2]{GoelDML2026} and~\cite[Theorem~3.1]{GoelReach2026}, and a withdrawn note~\cite{Alderliefste2026} proposed it as well; here Theorem~\ref{thm:sunit} packages the bound with a constant $A_k(d)$ depending only on the number of terms $k$ and the degree $d=[K:\Q]$, so that it is visibly linear in $\log|D_K|$ (with $D_K$ the discriminant of $K$), in $\sum_{v\in S}\log\Nm\mathfrak p_v$ and in the coefficient heights (Section~\ref{sec:sunit}, Remark~\ref{rem:sunit-history}). The announcement~\cite{Alpoge2026} also contains an effective theorem on cosets in algebraic groups (Appendix~\ref{app:lean}), from which a bound of the same shape can be derived, but with constants of Ackermann type. Our contribution lies in two points.
\begin{enumerate}
  \item \emph{Descent to $K$-rational families.} The reduction to $S$-unit equations takes place over the splitting field $E$ of $F$. We descend to $K$-rational subspaces (an effective form of~\cite[Theorem~3]{EvertseGyory1988}; Lemma~\ref{lem:tree}), model each of them on an \'etale $K$-algebra by an explicit Hilbert's Theorem~90 (Lemma~\ref{lem:etale}), and give generators for every infinite family (Lemma~\ref{lem:units}; these are the families of Gy\H{o}ry~\cite{Gyory1993}, made effective). The theorem on cosets in~\cite{Alpoge2026} (Appendix~\ref{app:lean}), applied to the subvariety of a torus that the reduction to $S$-unit equations produces, covers its $S$-unit points by finitely many cosets defined over $\overline{\Q}$, with constants of Ackermann type; it does not give this descent to $K$-rational families.
  \item \emph{A decision procedure.} Evertse and Gy\H{o}ry~\cite[\S3]{EvertseGyory1988} gave an algorithm deciding their uniform finiteness criterion; for a fixed ring, they noted in 1997 that finiteness of $\OKS^\times$-classes of solutions was ``as yet not effectively decidable''~\cite[p.~375]{EvertseGyory1997}. Theorem~\ref{thm:algorithm} decides, for a fixed $S$, whether $F(\bx)=b$ has solutions and whether it has infinitely many (and likewise finiteness of $\OKS^\times$-classes for $F(\bx)\in b\,\OKS^\times$), and lists the isolated solutions and the families (Remark~\ref{rem:EGalgorithm}). Beyond the bounds of Theorem~\ref{thm:sunit} and of (1), this needs two exact steps: the passage from $F(\bx)\in b\,\OKS^\times$ to $F(\bx)=b$ by a Smith normal form computation (Lemma~\ref{lem:units}(3)), and the treatment of a form of lower rank through its kernel module (Lemma~\ref{lem:rank}).
\end{enumerate}
Table~\ref{tab:beforeafter} compares the state of knowledge before and after this paper; Figure~\ref{fig:beforeafter} shows what changes for the set of solutions.

\begin{table}[t]
\centering
\footnotesize
\begin{tabular}{>{\raggedright\arraybackslash}p{0.18\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}}
\toprule
 & \textbf{Before this paper} & \textbf{After this paper} \\
\midrule
Norm form equations, $m\ge 3$ variables
 & Finiteness criteria over $\Q$~\cite{Schlickewei1977norm,Schmidt1971} and in general~\cite{EvertseGyory1988,Laurent1984}; finitely many families for every fixed $S$~\cite{EvertseGyory1988,Laurent1984,Schlickewei1977norm,Schmidt1972}; effective only for full norm forms~\cite[Ch.~2, \S5]{BorevichShafarevich1966}, \cite{FinckePohst1983,Simon2002}, special classes~\cite{Bajpai2023,Gyory1980,Gyory1998,GyoryLovasz1970,GyoryPapp1978,Vojta1983} and parametric pencils~\cite{AMZ2021,AMZ2026}.
 & Effective height bound (linear in $Q_S$ and $h(b)$) for non-degenerate modules; computable parametrization of all solutions in general (Theorem~\ref{thm:normform}). \\
\addlinespace
Decomposable form equations, $m\ge 3$ variables
 & Finiteness criteria~\cite{EvertseGyory1988,EvertseGyoryBook2015}; finitely many families for every fixed $S$, with a bound for their number~\cite{EvertseGyory1997,Gyory1993}; effective for triangularly connected forms~\cite{Gyory1998,Gyory2019,GyoryYu2006}.
 & Effective structure theorem for forms of full rank (Theorem~\ref{thm:decomposable}); for every form, the isolated solutions and a finite description of every infinite family are computable (Theorem~\ref{thm:algorithm}). \\
\addlinespace
Decision algorithms
 & No general algorithm in three or more variables: solvability only for full norm forms~\cite[Ch.~2, \S5]{BorevichShafarevich1966}, \cite{FinckePohst1983,Simon2002} and special classes~\cite{Bajpai2023,Gyory1976,Gyory1980,Gyory1998,Gyory2019,GyoryLovasz1970,GyoryPapp1978,GyoryYu2006,Vojta1983}; finiteness decided only for the uniform criterion~\cite[\S3]{EvertseGyory1988}, not for a fixed ring~\cite[p.~375]{EvertseGyory1997}.
 & Algorithm deciding existence and whether there are infinitely many, and listing the isolated solutions and the families (Theorem~\ref{thm:algorithm}). \\
\bottomrule
\end{tabular}
\caption{Before and after this paper. All results of this paper build on the effective Subspace Theorem announced by Alp\"oge and an anonymous collaborator~\cite{Alpoge2026}.}
\label{tab:beforeafter}
\end{table}

\subsection{Organization}
Section~\ref{sec:heights} fixes heights and states the effective Subspace Theorem. Section~\ref{sec:sunit} proves the bound for $S$-unit equations. Section~\ref{sec:descent} reduces decomposable form equations to finitely many terminal subspaces, Section~\ref{sec:terminal} parametrizes the solutions on each terminal subspace and proves Theorem~\ref{thm:decomposable}, Section~\ref{sec:normforms} treats norm forms and proves Theorem~\ref{thm:normform} (illustrated by Example~\ref{ex:biquadratic}), Section~\ref{sec:algorithm} proves Theorem~\ref{thm:algorithm}, and Section~\ref{sec:discussion} discusses the dependence on Theorem~\ref{thm:alpoge}, the size of the bounds and open questions. Appendix~\ref{app:units} collects the explicit estimates for units and unit-group linear systems needed in Lemma~\ref{lem:units}, Appendix~\ref{app:splitting} gives the explicit splitting-field construction for Lemma~\ref{lem:splitting}, and Appendix~\ref{app:lean} quotes the statement of~\cite{Alpoge2026} that we use.

\section{Heights and the effective Subspace Theorem}\label{sec:heights}

\subsection{Places and heights}
Let $K$ be a number field of degree $d=[K:\Q]$, with ring of integers $\cO_K$ and discriminant $D_K$. Let $M_K=M_K^\infty\cup M_K^0$ be its set of places, archimedean and finite. For $w\in M_K^\infty$ let $|a|_w=|\sigma_w(a)|$ for an embedding $\sigma_w\colon K\hookrightarrow\C$ inducing $w$, and let $\varepsilon_w\in\{1,2\}$ be the local degree ($\varepsilon_w=1$ if $w$ is real and $\varepsilon_w=2$ if $w$ is complex), so that $\sum_{w\in M_K^\infty}\varepsilon_w=d$. For $v\in M_K^0$ with prime ideal $\mathfrak p_v$ of norm $\Nm\mathfrak p_v=|\cO_K/\mathfrak p_v|$, put $|a|_v=(\Nm\mathfrak p_v)^{-\ord_{\mathfrak p_v}(a)}$, $|0|_v=0$ and $\varepsilon_v=1$. The product formula reads $\prod_{v\in M_K}|a|_v^{\varepsilon_v}=1$ for $a\in K^\times$.

For a finite set $T\subset M_K^0$ let $\cO_{K,T}$ and $\cO_{K,T}^\times$ be the $T$-integers and $T$-units of $K$, and put
\[
  Q_T=\sum_{v\in T}\log\Nm\mathfrak p_v .
\]
(In~\cite{Gyory2019} the set $S$ also contains the archimedean places, and $Q_S$ denotes the product of the norms $\Nm\mathfrak p_v$; our $Q_T$ is its logarithm.) For $\bx=(x_1,\dots,x_r)\in K^r\setminus\{0\}$ and $v\in M_K$ let $\|\bx\|_v=\max_i|x_i|_v$, and define
\[
  H_K(\bx)=\prod_{v\in M_K}\|\bx\|_v^{\varepsilon_v},\qquad h(\bx)=\frac1d\log H_K(\bx).
\]
Then $h$ is the absolute logarithmic projective height: it is invariant under scaling and under finite extensions of $K$~\cite[Chapter~1]{BombieriGubler2006}. For $\bx\in K^r$ we write $h(1,\bx)=h(1,x_1,\dots,x_r)$ for the affine height, and $h(a)=h(1,a)$ for $a\in K$. For linear forms $L_1,\dots,L_R\in K^r$ (identified with coefficient vectors) put $H(L)=\max_j h(1,L_j)$.

\subsection{The effective Subspace Theorem}
The following statement transcribes the effective Subspace Theorem of~\cite{Alpoge2026} into our notation; its normalizations of places and heights are those of Section~\ref{sec:heights}, and $h(\bx)$ is the projective height. Appendix~\ref{app:lean} quotes the announced statement verbatim.

\begin{theorem}[Alp\"oge and an anonymous collaborator~\cite{Alpoge2026}]\label{thm:alpoge}
Let $r\ge2$ and $R\ge1$, and let $t\ge0$ be an integer parameter; it fixes the margin $1/(t+1)$ in the exponent below. Let $K$ be a number field of degree $d$, let $L_1,\dots,L_R\in K^r$, and let $T\subset M_K^0$ be finite. Suppose that for every $w\in M_K^\infty$ we are given indices $f(w,1),\dots,f(w,r)$ such that $L_{f(w,1)},\dots,L_{f(w,r)}$ are linearly independent, and likewise indices $f(v,1),\dots,f(v,r)$ for every $v\in T$. Put
\[
  \Pi(\bx)=\prod_{v\in M_K^\infty\cup T}\ \prod_{i=1}^r\left(\frac{|L_{f(v,i)}\cdot\bx|_v}{\|\bx\|_v}\right)^{\varepsilon_v}
\]
and
\[
  C_{\mathrm{sub}}(r,R,d,t)=2^{(16(r+R+1))^{3r+70}(d+1)^7(t+1)^6\left(\lfloor\log_2((d+1)(t+1))\rfloor+1\right)^7}.
\]
If $\bx\in K^r\setminus\{0\}$ satisfies
\[
  \Pi(\bx)\le\exp\Bigl(-\bigl(r+\tfrac1{t+1}\bigr)d\,h(\bx)\Bigr)
  \quad\text{and}\quad
  h(\bx)>C_{\mathrm{sub}}(r,R,d,t)\bigl(1+H(L)+\log|D_K|+Q_T\bigr),
\]
then there is $\by\in K^r\setminus\{0\}$ with $\by\cdot\bx=0$ and $h(\by)\le 4^r(r+1)^2\bigl(1+H(L)\bigr)$.
\end{theorem}

The height bound for $\by$ does not depend on $t$, $T$, $d$ or $D_K$; only the threshold for $h(\bx)$ does. This keeps the constants in Sections~\ref{sec:sunit}--\ref{sec:terminal} elementary. For $r=2$, Theorem~\ref{thm:alpoge} contains effective forms of the theorems of Roth and Ridout, which~\cite{Alpoge2026} also states separately. Unlike Vojta's refinement~\cite{Vojta1989} (Section~\ref{sec:intro}), it puts every solution above an explicit height on a hyperplane of explicitly bounded height.

\subsection{Height calculus}
We collect the elementary height estimates used throughout. They follow from the triangle and ultrametric inequalities and the product formula.

\begin{proposition}\label{prop:heights}
Let $K$ be a number field of degree $d$.
\begin{enumerate}
\item For $k\ge1$ and $a_1,\dots,a_k\in K$: $h(1,a_1,\dots,a_k)\le\sum_i h(a_i)$; $h(a_1+\dots+a_k)\le\log k+h(1,a_1,\dots,a_k)$; $h(a_1\cdots a_k)\le\sum_i h(a_i)$. For $a\in K^\times$, $h(a^{-1})=h(a)$ and
\[
  \sum_{v\in M_K^0,\ |a|_v\ne1}\log\Nm\mathfrak p_v\le 2d\,h(a).
\]
\item Let $A\in M_{p\times q}(K)$ have rows $A_i$ with $h(1,A_i)\le H_A$, and write $h(1,A)$ for the affine height of all its entries. For $\bx\in K^q$ with $A\bx\ne0$, $h(A\bx)\le\log q+h(1,A)+h(\bx)$, and the same holds with affine heights on both sides. If $p=q$ and $\det A\ne0$, then $h(\det A)$ and $h(1,A^{-1})$ are at most $\frac q2\log q+qH_A$. If $p\ge q$ and $\rank A=q$, then $h(\bx)\le(\frac q2+1)\log q+qH_A+h(A\bx)$ for every $\bx\ne0$.
\item (Elimination.) Let $r\ge2$ and $\by\in K^r\setminus\{0\}$, pick $j_0$ with $y_{j_0}\ne0$ and put $\tilde\by=y_{j_0}^{-1}\by$. Let $M_\by$ be the $r\times(r-1)$ matrix with columns $\mathbf e_j-\tilde y_j\mathbf e_{j_0}$ ($j\ne j_0$). Then $M_\by\colon K^{r-1}\to\ker(\by)$ is an isomorphism, $h(1,M_\by)=h(\by)$, and for $\bx=M_\by\bz\ne0$ the vector $\bz$ consists of the coordinates of $\bx$ other than $x_{j_0}$, with $h(\bz)\le h(\bx)\le\log(r-1)+h(\by)+h(\bz)$. For a linear form $L$ and a matrix $P$, $h(1,M_\by^{\mathsf T}L)\le\log2+h(\by)+h(1,L)$ and $h(1,PM_\by)\le\log2+h(1,P)+h(\by)$.
\item (Trace descent.) Let $E/K$ be a finite extension of degree $s$, $\bx\in K^r\setminus\{0\}$, and $\by\in E^r\setminus\{0\}$ with $\by\cdot\bx=0$. Choose $j_0$ with $y_{j_0}\ne0$ and put $\by_K=\Tr_{E/K}(y_{j_0}^{-1}\by)$. Then $\by_K\in K^r$, its $j_0$-th coordinate is $s\ne0$, $\by_K\cdot\bx=0$, and $h(\by_K)\le h(1,\by_K)\le\log s+s\,h(\by)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The first three bounds follow from $\max(1,|a_1+\dots+a_k|_w)\le k\max(1,|a_1|_w,\dots,|a_k|_w)$ at archimedean $w$ and the ultrametric inequality at finite $v$. If $|a|_v\ne1$ then $\log\Nm\mathfrak p_v$ is at most $\log\max(1,|a|_v)$ or $\log\max(1,|a^{-1}|_v)$; summing over $v$ gives at most $d\,h(a)+d\,h(a^{-1})=2d\,h(a)$.

(2) At archimedean $w$, $|(A\bx)_i|_w\le q\|(1,A)\|_w\|\bx\|_w$; at finite $v$ the factor $q$ disappears. Taking the product over all places gives the first claim. If $p=q$, Hadamard's inequality gives $|\det A|_w\le q^{q/2}\prod_i\|(1,A_i)\|_w$ and the same bound for every cofactor; at finite places $\max(|\det A|_v,|C_{ij}|_v)\le\prod_i\|(1,A_i)\|_v$. Since every factor is at least $1$, this bounds $h(\det A)=h(1,\det A)$ and $h(1,A^{-1})=h(\det A,\operatorname{adj}A)$. If $\rank A=q$, pick an invertible $q\times q$ submatrix $B$ formed by rows of $A$. Then $B\bx$ is a subvector of $A\bx$, so $h(B\bx)\le h(A\bx)$, and $\bx=B^{-1}(B\bx)$ gives the last bound.

(3) Since $\tilde y_{j_0}=1$, $\|(1,M_\by)\|_v=\|(1,\tilde\by)\|_v=\|\tilde\by\|_v$, so $h(1,M_\by)=h(\by)$. For $\bx=M_\by\bz$ we have $x_j=z_j$ for $j\ne j_0$ and $x_{j_0}=-\sum_{j\ne j_0}\tilde y_jz_j$, which gives both bounds for $h(\bx)$. The entries of $M_\by^{\mathsf T}L$ and of $PM_\by$ are sums of two terms, which gives the factor $2$ at archimedean places.

(4) Let $\sigma_1,\dots,\sigma_s$ be the $K$-embeddings of $E$ into a Galois closure $\widetilde E$. Then $\by_K=\sum_\ell\sigma_\ell(\tilde\by)$, its $j_0$-th coordinate is $s$, and $\by_K\cdot\bx=\Tr_{E/K}(\tilde\by\cdot\bx)=0$. At archimedean places $w$ of $\widetilde E$, $\|(1,\by_K)\|_w\le s\prod_\ell\|(1,\sigma_\ell\tilde\by)\|_w$, and at finite places the factor $s$ disappears; since $h(1,\sigma_\ell\tilde\by)=h(\tilde\by)=h(\by)$, the bound follows.
\end{proof}

Iterating the elimination of Proposition~\ref{prop:heights}(3) gives coordinates on a flag of subspaces with controlled heights.

\begin{lemma}\label{lem:flag}
Let $L_1,\dots,L_R\in K^m$, let $0\le k\le m-1$, and let $V_0=K^m\supsetneq V_1\supsetneq\dots\supsetneq V_k$ be obtained by successive eliminations with vectors $\by^{(1)}\in K^m,\dots,\by^{(k)}\in K^{m-k+1}$, so that $M_{V_0}=I_m$ and $M_{V_i}=M_{V_{i-1}}M_{\by^{(i)}}\in M_{m\times(m-i)}(K)$. Put $Y_k=k\log2+\sum_{i\le k}h(\by^{(i)})$ and $L_j^{(k)}=M_{V_k}^{\mathsf T}L_j$. Then $h(1,M_{V_k})\le Y_k$ and $H(L^{(k)})\le H(L)+Y_k$, and for $\bx=M_{V_k}\bz\in V_k\setminus\{0\}$ the vector $\bz\in K^{m-k}$ consists of $m-k$ coordinates of $\bx$ and $h(\bz)\le h(\bx)\le\log(m-k)+Y_k+h(\bz)$.
\end{lemma}

\begin{proof}
Induction on $k$ using Proposition~\ref{prop:heights}(3): $h(1,M_{V_i})\le\log2+h(1,M_{V_{i-1}})+h(\by^{(i)})$ and $h(1,L_j^{(i)})\le\log2+h(\by^{(i)})+h(1,L_j^{(i-1)})$. Each elimination deletes one coordinate and keeps the others, so $\bz$ is a subvector of $\bx$; the upper bound for $h(\bx)$ is Proposition~\ref{prop:heights}(2).
\end{proof}

\section{Effective \texorpdfstring{$S$}{S}-unit equations}\label{sec:sunit}

The deduction of finiteness for $S$-unit equations from the Subspace Theorem is classical~\cite{Evertse1984,Laurent1984,vdPoortenSchlickewei1991}. We carry it out with Theorem~\ref{thm:alpoge} and package the bound with a constant $A_k(d)$ depending only on $k$ and $d$, so that linearity in $\log|D_K|$, $Q_S$ and the coefficient heights is explicit (Remark~\ref{rem:sunit-history}).

\begin{definition}\label{def:Ak}
For $d\ge1$ and $k\ge2$ define $A_k(d)\in\N$ by $A_2(d)=2\,C_{\mathrm{sub}}(2,3,d,1)$ and, for $k\ge3$,
\[
  A_k(d)=\max\Bigl(2\,C_{\mathrm{sub}}(k,k+1,d,1),\ 16\,d^2k^2\,5^k(k+1)^2A_{k-1}(d)^2\Bigr).
\]
\end{definition}

\begin{theorem}\label{thm:sunit}
Let $K$ be a number field of degree $d$, $S\subset M_K^0$ finite, $k\ge2$, and $a_1,\dots,a_k\in K^\times$ with $\max_ih(a_i)\le H_a$. Let $(u_1,\dots,u_k)\in(\OKS^\times)^k$ satisfy
\[
  a_1u_1+\dots+a_ku_k=1
\]
with $\sum_{i\in I}a_iu_i\ne0$ for every nonempty proper subset $I\subsetneq\{1,\dots,k\}$. Then
\[
  h(1,u_1,\dots,u_k)\le B_{\mathrm{unit}}(k,d,|D_K|,Q_S,H_a):=A_k(d)\bigl(1+\log|D_K|+Q_S+2dkH_a\bigr)+kH_a .
\]
Moreover, the finitely many such solutions can be listed by an algorithm.
\end{theorem}

\begin{proof}
\emph{Reduction to $a_i=1$.} We first prove: for every finite $T\subset M_K^0$ and every $\bx\in(\cO_{K,T}^\times)^k$ with $x_1+\dots+x_k=1$ and no vanishing proper subsum,
\begin{equation}\label{eq:unweighted}
  h(1,x_1,\dots,x_k)\le A_k(d)\,L_T,\qquad L_T:=1+\log|D_K|+Q_T .
\end{equation}
This implies the theorem. Indeed, put $x_i=a_iu_i$ and $T_a=S\cup\{v\in M_K^0:|a_i|_v\ne1\text{ for some }i\}$. Then $x_i\in\cO_{K,T_a}^\times$, the equation $\sum x_i=1$ has no vanishing proper subsum, and by Proposition~\ref{prop:heights}(1) $Q_{T_a}\le Q_S+2d\sum_ih(a_i)\le Q_S+2dkH_a$. Since $u_i=a_i^{-1}x_i$, $h(1,\bu)\le h(1,\bx)+\sum_ih(a_i^{-1})\le h(1,\bx)+kH_a$. We record the result:
\begin{equation}\label{eq:weighted}
  h(1,u_1,\dots,u_k)\le A_k(d)\bigl(1+\log|D_K|+Q_S+2dkH_a\bigr)+kH_a .
\end{equation}

We prove \eqref{eq:unweighted} by induction on $k$, using \eqref{eq:weighted} for smaller $k$.

\emph{Affine and projective heights.} At $v\notin T$ all $|x_j|_v=1$. At $v\in T$, $1=|x_1+\dots+x_k|_v\le\|\bx\|_v$; at archimedean $w$, $1\le k\|\bx\|_w$. Hence
\begin{equation}\label{eq:affproj}
  h(\bx)\le h(1,\bx)\le h(\bx)+\log k .
\end{equation}

\emph{The Subspace inequality.} Take the $R=k+1$ forms $L_j(\mathbf X)=X_j$ ($1\le j\le k$) and $L_{k+1}(\mathbf X)=X_1+\dots+X_k$; then $H(L)=0$. At each $v\in M_K^\infty\cup T$ choose $i(v)$ with $|x_{i(v)}|_v=\|\bx\|_v$ and use the forms $L_j$ ($j\ne i(v)$) together with $L_{k+1}$; they have determinant $\pm1$. Since $L_{k+1}\cdot\bx=1$,
\[
  \prod_{i}\frac{|L_{f(v,i)}\cdot\bx|_v}{\|\bx\|_v}=\frac{\prod_{j=1}^k|x_j|_v}{\|\bx\|_v^{k+1}} .
\]
By the product formula $\prod_{v\in M_K^\infty\cup T}\prod_j|x_j|_v^{\varepsilon_v}=1$, and $\prod_{v\in M_K^\infty\cup T}\|\bx\|_v^{(k+1)\varepsilon_v}=H_K(\bx)^{k+1}$. Hence
\[
  \Pi(\bx)=\exp\bigl(-(k+1)d\,h(\bx)\bigr)\le\exp\bigl(-(k+\tfrac12)d\,h(\bx)\bigr).
\]

\emph{Application of Theorem~\ref{thm:alpoge}.} We apply it with $r=k$, $R=k+1$, $t=1$. If $h(\bx)\le C_{\mathrm{sub}}(k,k+1,d,1)L_T$, then by \eqref{eq:affproj} $h(1,\bx)\le 2C_{\mathrm{sub}}(k,k+1,d,1)L_T\le A_k(d)L_T$. Otherwise there is $\by\in K^k\setminus\{0\}$ with $\by\cdot\bx=0$ and $h(\by)\le4^k(k+1)^2$.

\emph{The case $k=2$.} From $x_1+x_2=1$ and $y_1x_1+y_2x_2=0$ we get $y_1,y_2\ne0$ and $y_1\ne y_2$, hence $x_1=y_2/(y_2-y_1)$, $x_2=-y_1/(y_2-y_1)$ and $h(\bx)=h(\by)\le144<C_{\mathrm{sub}}(2,3,d,1)$, a contradiction. So \eqref{eq:unweighted} holds for $k=2$.

\emph{The case $k\ge3$.} Pick $j_0$ with $y_{j_0}\ne0$, put $\tilde\by=y_{j_0}^{-1}\by$ and subtract $\sum_j\tilde y_jx_j=0$ from $\sum_jx_j=1$:
\[
  \sum_{j\in J}(1-\tilde y_j)x_j=1,\qquad J=\{j\ne j_0:\tilde y_j\ne1\}.
\]
Here $J\ne\emptyset$, and we choose an inclusion-minimal $J_0\subseteq J$ with $\sum_{j\in J_0}(1-\tilde y_j)x_j=1$; this equation has no vanishing proper subsum, and $1\le|J_0|\le k-1$. Its coefficients $c_j=1-\tilde y_j$ satisfy $h(c_j)\le\log2+4^k(k+1)^2\le5^k(k+1)^2=:H_1$. Fix $j_1\in J_0$. If $|J_0|=1$ then $h(x_{j_1})=h(c_{j_1})\le H_1$. Otherwise \eqref{eq:weighted} for $|J_0|$ terms (note that $A_k(d)$ is non-decreasing in $k$) gives
\[
  h(x_{j_1})\le A_{k-1}(d)\bigl(L_T+2d(k-1)H_1\bigr)+(k-1)H_1\le 3dkH_1A_{k-1}(d)L_T .
\]
Now return to $\sum_jx_j=1$. Since it has no vanishing proper subsum, $1-x_{j_1}=\sum_{j\ne j_1}x_j\ne0$, and the $(k-1)$-term equation $\sum_{j\ne j_1}a'x_j=1$ with $a'=(1-x_{j_1})^{-1}$ has no vanishing proper subsum either. Its coefficient satisfies $h(a')\le\log2+h(x_{j_1})\le 4dkH_1A_{k-1}(d)L_T=:H_2$. By \eqref{eq:weighted} for $k-1$ terms,
\[\begin{aligned}
  h\bigl(1,(x_j)_{j\ne j_1}\bigr)
  &\le A_{k-1}(d)\bigl(L_T+2d(k-1)H_2\bigr)+(k-1)H_2\\
  &\le\bigl(A_{k-1}(d)+12d^2k(k-1)H_1A_{k-1}(d)^2\bigr)L_T .
\end{aligned}\]
Since $h(1,\bx)\le h(1,x_{j_1})+h(1,(x_j)_{j\ne j_1})$,
\[
  h(1,\bx)\le\bigl(3dkH_1A_{k-1}+A_{k-1}+12d^2k^2H_1A_{k-1}^2\bigr)L_T\le16d^2k^2H_1A_{k-1}(d)^2L_T\le A_k(d)L_T .
\]
This proves \eqref{eq:unweighted}.

\emph{Listing.} Every coordinate satisfies $h(u_i)\le B:=B_{\mathrm{unit}}$. An element of $K$ of height at most $B$ has a primitive minimal polynomial over $\Z$ of degree at most $d$ with coefficients at most $2^d\exp(dB)$ in absolute value. Factoring these finitely many polynomials over $K$ lists all $S$-units of height at most $B$, and testing all $k$-tuples lists the solutions.
\end{proof}

\begin{remark}\label{rem:sunit-history}
The structure of this argument is that of Evertse~\cite{Evertse1984}, of van der Poorten and Schlickewei~\cite{vdPoortenSchlickewei1991}, and of Laurent~\cite{Laurent1984}; compare also the minimal-subsum induction in~\cite[\S4]{ESS2002}. With Theorem~\ref{thm:alpoge} every step is explicit; this was carried out earlier in~\cite[Theorem~4.2]{GoelDML2026} and~\cite[Theorem~3.1 and Appendix~A]{GoelReach2026}. We write the bound so that $A_k(d)$ depends only on $k$ and $d$; it stays linear in $L_T$ because the coefficient $a'$ has height linear in $L_T$ and \eqref{eq:weighted} is linear in $H_a$. A withdrawn note~\cite{Alderliefste2026} proposed a computable height bound and a terminating algorithm for these equations from the same input, by that induction. For $k=2$, explicit bounds by Baker's method go back to Gy\H{o}ry~\cite{Gyory1979}; see~\cite{GyoryYu2006,Gyory2019}. For fixed $K$ and $S$ they are much sharper than ours, but they depend on $\max_{v\in S}\Nm\mathfrak p_v$ and on the $S$-regulator, so they are not linear in $Q_S$. For $k=2$ a linear bound follows directly from Theorem~\ref{thm:alpoge} with $r=2$, and Remark~\ref{rem:weakabc} uses it; the point of Theorem~\ref{thm:sunit} is $k\ge3$. A bound of the same linear shape, with constants of Ackermann type, can also be derived from the effective theorem on cosets in algebraic groups in~\cite{Alpoge2026} (Appendix~\ref{app:lean}), applied to the torus $\mathbb G_m^k$ and the hyperplane $a_1X_1+\dots+a_kX_k=1$: there the coset alternative forces a vanishing subsum.
\end{remark}

\begin{remark}\label{rem:weakabc}
Linearity in $Q_S$ has the following consequence. For $k=2$ and $K=\Q$, applying Theorem~\ref{thm:sunit} to $\frac ac+\frac bc=1$, where $a,b,c$ are coprime positive integers with $a+b=c$ and $S$ is the set of primes dividing $abc$, gives $\log c\le A_2(1)\bigl(1+\log\operatorname{rad}(abc)\bigr)$, that is, $c\le\exp(A_2(1))\operatorname{rad}(abc)^{A_2(1)}$: a weak form of the $abc$ conjecture, with a fixed exponent. An inequality of this form, with another explicit constant, is derived directly from the statement of~\cite{Alpoge2026} in~\cite[\S10, (23)]{FortyOne2026}. This is a case of Surroca's equivalence~\cite{Surroca2007} between $abc$-type inequalities and bounds, depending only on $Q_S$, for the solutions of $u+v=1$ in $S$-units. Surroca~\cite{Surroca2007} and Gy\H{o}ry~\cite{Gyory2008,Gyory2022} also derived $abc$-type inequalities over number fields from explicit bounds for $S$-unit equations obtained by Baker's method. Those inequalities, like the bounds over $\Q$ from linear forms in logarithms~\cite{StewartTijdeman1986,StewartYu2001}, are exponential in a power of $\operatorname{rad}(abc)$. Conversely, an effective $abc$ conjecture would improve the bounds for $S$-unit equations; see~\cite{Gyory2022}. The fixed exponent here reflects the strength of Theorem~\ref{thm:alpoge}, whose threshold is linear in $Q_T$; the announcement~\cite{Alpoge2026} also contains an $abc$ inequality.
\end{remark}

The following consequence handles vanishing sums and supplies the ratio bound that drives the subspace descent of Section~\ref{sec:descent}.

\begin{corollary}\label{cor:partition}
Let $K$ be a number field of degree $d$, let $T\subset M_K^0$ be finite, $k\ge2$, and $a_1,\dots,a_k\in K^\times$ with $\max_ih(a_i)\le H_a$. If $(u_1,\dots,u_k)\in(\cO_{K,T}^\times)^k$ satisfies $a_1u_1+\dots+a_ku_k=0$, then $\{1,\dots,k\}$ is a disjoint union of sets $I_1,\dots,I_q$ with $|I_\ell|\ge2$, such that $\sum_{i\in I_\ell}a_iu_i=0$ has no vanishing proper subsum, and for $i,j\in I_\ell$
\[
  h(u_i/u_j)\le B_{\mathrm{unit}}\bigl(\max(2,k-1),d,|D_K|,Q_T,2H_a\bigr).
\]
\end{corollary}

\begin{proof}
Split $\{1,\dots,k\}$ into minimal vanishing subsets; each has at least two elements because no $a_iu_i$ vanishes. For $j\in I_\ell$, dividing by $-a_ju_j$ gives the equation $\sum_{i\in I_\ell\setminus\{j\}}(-a_i/a_j)(u_i/u_j)=1$ with no vanishing proper subsum and coefficients of height at most $2H_a$. If $|I_\ell|=2$ then $h(u_i/u_j)=h(a_j/a_i)\le2H_a$, which is below the stated bound; otherwise apply Theorem~\ref{thm:sunit}, and use that $B_{\mathrm{unit}}$ is non-decreasing in $k$.
\end{proof}

\section{Descent to terminal subspaces}\label{sec:descent}

\subsection{Setup}
Let $K$ be a number field of degree $d_K$ and discriminant $D_K$, and let $S\subset M_K^0$ be finite. Let $F\in K[X_1,\dots,X_m]$ be a decomposable form of degree $n\ge1$ that splits over a finite Galois extension $E/K$ into linear factors $L_1,\dots,L_n$ (not to be confused with the extension field $L$ of Sections~\ref{sec:intro} and~\ref{sec:normforms}):
\begin{equation}\label{eq:F}
  F(\mathbf X)=c\prod_{i=1}^nL_i(\mathbf X),\qquad c\in K^\times,\quad L_i(\mathbf X)=\sum_{j=1}^m\alpha_{ij}X_j\in E[\mathbf X]\setminus\{0\}.
\end{equation}
Write $e=[E:K]$, $d_E=[E:\Q]$, $G=\Gal(E/K)$, $D_E$ for the discriminant of $E$, and $H(L)=\max_ih(1,\alpha_{i1},\dots,\alpha_{im})$. Fix $b\in K^\times$. We study at the same time
\begin{equation}\label{eq:U}
  F(\bx)\in b\,\OKS^\times,\qquad \bx\in\OKS^m,
\end{equation}
and
\begin{equation}\label{eq:E}
  F(\bx)=b,\qquad \bx\in\OKS^m .
\end{equation}
In this section and the next we assume that $F$ has \emph{full rank}: $\rank_E\{L_1,\dots,L_n\}=m$. Section~\ref{sec:algorithm} reduces the general case to this one and explains how to compute $E$ and the factorization \eqref{eq:F} from the coefficients of $F$.

\begin{definition}\label{def:terminal}
Let $V\subseteq K^m$ be a $K$-subspace of dimension $r\ge1$.
\begin{enumerate}
\item $V$ is \emph{$F$-admissible} if no $L_i$ vanishes identically on $V$.
\item Two indices $i,j$ are \emph{$V$-proportional} if $L_i|_V\in E^\times L_j|_V$. Let $q(V)$ be the number of $V$-proportionality classes. Since the restrictions span $(V\otimes_KE)^*$, $q(V)\ge r$.
\item An $F$-admissible $V$ is \emph{terminal} if $q(V)=r$, that is, if one representative from each proportionality class gives a basis of $(V\otimes_KE)^*$.
\end{enumerate}
\end{definition}

On a terminal subspace, $F$ is a constant times a product of powers of $r$ independent linear forms; Section~\ref{sec:terminal} shows that it is then a product of norms from an \'etale $K$-algebra. The descent below shows that all solutions lie on finitely many terminal subspaces of explicitly bounded height.

\subsection{The linear factors are \texorpdfstring{$S$}{S}-units}

\begin{lemma}\label{lem:Tprime}
Let $T'$ be the set of finite places $w$ of $E$ such that $w$ lies above $S$, or $|c|_w\ne1$, or $|b|_w\ne1$, or $\max_{i,j}|\alpha_{ij}|_w>1$. Then:
\begin{enumerate}
\item for every solution $\bx$ of \eqref{eq:U} and every $i$, $L_i(\bx)\in\cO_{E,T'}^\times$;
\item $Q_{T'}\le e\,Q_S+2d_E\bigl(h(c)+h(b)\bigr)+nd_EH(L)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $w\notin T'$. Then $|x_j|_w\le1$ and $|\alpha_{ij}|_w\le1$, so $|L_i(\bx)|_w\le1$ for all $i$. Writing $F(\bx)=bu$ with $u\in\OKS^\times$, we have $\prod_i|L_i(\bx)|_w=|c^{-1}bu|_w=1$, so every $|L_i(\bx)|_w=1$.

(2) Above each $v\in S$ the norms of the places of $E$ multiply to at most $(\Nm\mathfrak p_v)^e$. Proposition~\ref{prop:heights}(1), applied in $E$, bounds the contributions of $c$ and $b$ by $2d_Eh(c)$ and $2d_Eh(b)$. If $\max_j|\alpha_{ij}|_w>1$ then $\log\Nm\mathfrak p_w\le\log\max(1,\max_j|\alpha_{ij}|_w)$, and summing over $w$ gives at most $d_Eh(1,L_i)\le d_EH(L)$ for each $i$.
\end{proof}

\subsection{One descent step}
Whenever an admissible subspace $V$ of dimension $r$ is not terminal ($q(V)>r$), the representatives of its proportionality classes satisfy a minimal linear dependence of length at most $r+1$ whose values at any solution are $T'$-units of $E$. Corollary~\ref{cor:partition} therefore bounds a ratio $\lambda=L_{i_1}(\bx)/L_{i_2}(\bx)$, and trace descent turns the resulting $E$-linear relation into a $K$-rational hyperplane drop with controlled height.

For a subspace $V$ obtained from $K^m$ by $k$ eliminations as in Lemma~\ref{lem:flag}, we write $\bx=M_V\bz$ with $\bz\in K^{m-k}$ and $L_i^{(V)}=M_V^{\mathsf T}L_i$, so that $L_i(\bx)=L_i^{(V)}\cdot\bz$ and $H(L^{(V)})\le H(L)+Y_k$.

\begin{lemma}\label{lem:descentstep}
Let $V$ be $F$-admissible and not terminal, of dimension $r=m-k\ge2$, obtained by $k$ eliminations with parameter $Y_k$ (the quantity of Lemma~\ref{lem:flag} for this flag). Put
\[
  H_{\mathrm{circ}}=(r+1)\bigl(H(L)+Y_k\bigr)+r\log r,\qquad B_{\mathrm{rat}}=B_{\mathrm{unit}}\bigl(r,d_E,|D_E|,Q_{T'},2H_{\mathrm{circ}}\bigr).
\]
There is a computable finite set $\cW(V)$ of subspaces $V'=M_V(\ker\by_K)\subsetneq V$ of dimension $r-1$, with $\by_K\in K^r\setminus\{0\}$ and
\begin{equation}\label{eq:yK}
  h(\by_K)\le\log e+e\bigl(2(H(L)+Y_k)+B_{\mathrm{rat}}+\log2\bigr),
\end{equation}
such that every solution of \eqref{eq:U} lying in $V$ lies in some $V'\in\cW(V)$.
\end{lemma}

\begin{proof}
Since $q(V)>r$, the representatives $L_i^{(V)}$ of the proportionality classes are linearly dependent over $E$. Choose a minimal dependent set $J$ (a circuit) by Gaussian elimination. Its elements are nonzero and pairwise non-proportional, so $3\le|J|\le r+1$. Put $p=|J|-1$ and choose $p$ linearly independent columns of the $(p+1)\times r$ matrix with rows $L_i^{(V)}$, $i\in J$. The signed $p\times p$ minors $\Delta_i$ are all nonzero, satisfy $\sum_{i\in J}\Delta_iL_i^{(V)}=0$, and by Proposition~\ref{prop:heights}(2)
\[
  h(\Delta_i)\le\tfrac p2\log p+pH(L^{(V)})\le H_{\mathrm{circ}} .
\]
Let $\bx=M_V\bz$ be a solution of \eqref{eq:U} in $V$. By Lemma~\ref{lem:Tprime}, the numbers $L_i(\bx)$ are $T'$-units of $E$, and $\sum_{i\in J}\Delta_iL_i(\bx)=0$. By Corollary~\ref{cor:partition} over $E$, there are $i_1\ne i_2$ in $J$ such that $\lambda=L_{i_1}(\bx)/L_{i_2}(\bx)$ satisfies $h(\lambda)\le B_{\mathrm{rat}}$. Thus $\lambda$ lies in the finite computable set of $T'$-units of $E$ of height at most $B_{\mathrm{rat}}$, and $\bz$ lies in the kernel of $L_\lambda=L_{i_1}^{(V)}-\lambda L_{i_2}^{(V)}$. As $i_1,i_2$ represent different proportionality classes, $L_\lambda\ne0$, and $h(L_\lambda)\le\log2+2H(L^{(V)})+h(\lambda)$. Trace descent (Proposition~\ref{prop:heights}(4)) turns $L_\lambda$ into $\by_K\in K^r\setminus\{0\}$ with $\by_K\cdot\bz=0$ and the bound \eqref{eq:yK}. Let $\cW(V)$ consist of the subspaces $M_V(\ker\by_K)$, with elimination matrix $M_VM_{\by_K}$, over all pairs $i_1\ne i_2$ in $J$ and all candidate $\lambda$.
\end{proof}

\subsection{The descent tree}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x=1cm,y=1cm,
  >=Stealth,
  lab/.style={font=\footnotesize},
  tiny/.style={font=\scriptsize},
  nodebox/.style={draw=black!75,rounded corners=2.5pt,fill=white,align=center,inner xsep=5.5pt,inner ysep=4.5pt,line width=0.65pt,font=\scriptsize},
  leafbox/.style={draw=newgreen!90!black,rounded corners=2.5pt,fill=newgreen!14,align=center,inner xsep=5.5pt,inner ysep=4.5pt,line width=0.95pt,font=\scriptsize},
  prunebox/.style={draw=black!50,dashed,rounded corners=2.5pt,fill=black!5,align=center,inner xsep=5.5pt,inner ysep=4.5pt,line width=0.65pt,font=\scriptsize,text=black!75}
]
\node[tiny,anchor=center,align=center,text=black!75] (d0) at (-7.95, 4.35) {\textbf{$k=0$}\\$r=3,\,Y_0=0$};
\node[tiny,anchor=center,align=center,text=black!75] (d1) at (-7.95, 0.85) {\textbf{$k=1$}\\$r=2,\,Y_1\le\overline{Y}_1$};
\node[tiny,anchor=center,align=center,text=black!75] (d2) at (-7.95,-1.75) {\textbf{$k=2$}\\$r=1,\,Y_2\le Y_{\max}$};

\draw[->,black!50,line width=0.6pt] (d0.south) -- (d1.north);
\draw[->,black!50,line width=0.6pt] (d1.south) -- (d2.north);

\node[nodebox] (root) at (0.80, 4.35) {%
  \textbf{Root $V_0=\Q^3\cong\langle 1,\sqrt2,\sqrt3\rangle$} \quad ($r=3,\ q(V_0)=4>3$, non-terminal)\\[1.5pt]
  circuit: $L_{++}-L_{+-}-L_{-+}+L_{--}=0$ \ ($|J|=4,\ h(\Delta_i)\le H_{\mathrm{circ}}$)
};

\node[tiny,draw=black!25,rounded corners=2pt,fill=black!2,inner xsep=6pt,inner ysep=3.2pt,align=center,text=black!85] (step1) at (0.80, 2.86) {%
  Cor.~\ref{cor:partition}: $h(\lambda)\le B_{\mathrm{rat}}$ ($\lambda=L_{i_1}/L_{i_2}\in\cO_{E,T'}^\times$)\\[1.5pt]
  trace descent: $\by_K=\Tr_{E/K}(\tilde L_\lambda)\in K^r$,\quad $W=M_V(\ker\by_K)$
};

\node[leafbox,minimum width=2.25cm,minimum height=1.38cm] (v1) at (-5.40, 0.85) {%
  $V_1=\Q(\sqrt2)$\\
  $q=2,\,\rho_S=1$\\
  \textbf{terminal} (Pell)
};
\node[leafbox,minimum width=2.25cm,minimum height=1.38cm] (v2) at (-2.50, 0.85) {%
  $V_2=\Q(\sqrt3)$\\
  $q=2,\,\rho_S=1$\\
  \textbf{terminal} (Pell)
};
\node[leafbox,minimum width=2.45cm,minimum height=1.38cm] (v3) at (0.50, 0.85) {%
  $V_3=\sqrt2\Q(\sqrt6)$\\
  $q=2,\,\rho_S=1$\\
  \textbf{terminal} (Pell)
};
\node[nodebox,minimum width=2.82cm,minimum height=1.38cm] (vp) at (3.78, 0.85) {%
  $V'=\{x_1=x_3\}$\\
  $q=4>2$, non-terminal\\
  circuit $|J|=3$
};
\node[prunebox,minimum width=2.30cm,minimum height=1.38cm] (pr) at (6.98, 0.85) {%
  $L_i|_V\equiv 0$\\
  (general $F$)\\
  pruned ($b\ne 0$)
};

\draw[->,line width=0.7pt,black!70] (root.south) -- (step1.north);
\draw[line width=0.7pt,black!70] (step1.south) -- (0.80, 1.98);
\draw[->,line width=0.7pt,black!70,rounded corners=3pt] (0.80, 1.98) -| (v1.north);
\draw[->,line width=0.7pt,black!70,rounded corners=3pt] (0.80, 1.98) -| (v2.north);
\draw[->,line width=0.7pt,black!70,rounded corners=3pt] (0.80, 1.98) -| (v3.north);
\draw[->,line width=0.7pt,black!70,rounded corners=3pt] (0.80, 1.98) -| (vp.north);
\draw[->,line width=0.65pt,black!50,dashed,rounded corners=3pt] (3.78, 1.98) -| (pr.north);

\node[leafbox,minimum width=2.55cm,minimum height=1.38cm] (l1) at (2.10, -1.75) {%
  $V''_1=\Q\cdot(1,2,1)$\\
  $q=1,\,\rho_S=0$\\
  \textbf{terminal} (isolated)
};
\node[leafbox,minimum width=2.55cm,minimum height=1.38cm] (l2) at (5.30, -1.75) {%
  line $V''_2\subset V'$\\
  $q=1,\,\rho_S=0$\\
  \textbf{terminal} (isolated)
};
\node[lab,text=black!65] (dots) at (7.35, -1.75) {$\cdots$};

\draw[line width=0.7pt,black!70] (vp.south) -- (3.78, -0.52);
\draw[->,line width=0.7pt,black!70,rounded corners=3pt] (3.78, -0.52) -| (l1.north);
\draw[->,line width=0.7pt,black!70,rounded corners=3pt] (3.78, -0.52) -| (l2.north);
\draw[->,line width=0.65pt,black!50,dotted,rounded corners=3pt] (5.30, -0.52) -| (dots.north);
\node[tiny,anchor=east,text=black!80] at (3.62, -0.18) {2nd step ($\overline{Y}_1\to\overline{Y}_2$)};

\node[tiny,draw=black!30,rounded corners=2.5pt,fill=black!2,inner xsep=9pt,inner ysep=4.5pt,anchor=center] at (0.80,-3.18) {%
  \tikz[baseline=-2.4pt]\draw[newgreen!90!black,fill=newgreen!14,line width=0.8pt,rounded corners=0.8pt] (0,0) rectangle (0.28,0.17);\ \textbf{Terminal leaf} ($q(V)=\dim V$)%
  \hspace{0.85em}\textbar\hspace{0.85em}%
  \tikz[baseline=-2.4pt]\draw[black!75,fill=white,line width=0.65pt,rounded corners=0.8pt] (0,0) rectangle (0.28,0.17);\ \textbf{Non-terminal} ($q(V)>\dim V$, branches)%
  \hspace{0.85em}\textbar\hspace{0.85em}%
  \tikz[baseline=-2.4pt]\draw[black!55,dash pattern=on 2pt off 1.1pt,fill=black!5,line width=0.65pt,rounded corners=0.8pt] (0,0) rectangle (0.28,0.17);\ \textbf{Inadmissible} ($L_i|_V\equiv 0$, discarded)%
};
\end{tikzpicture}%
}
\caption{Effective descent tree (Lemmas~\ref{lem:descentstep} and~\ref{lem:tree}) illustrated on the $3$-variable norm form $F(\bx)=\Nm_{\Q(\sqrt2,\sqrt3)/\Q}(x_1+x_2\sqrt2+x_3\sqrt3)$ ($K=\Q$, $S=\emptyset$, $m=3$, $n=4$, $E=\Q(\sqrt2,\sqrt3)$, Example~\ref{ex:biquadratic}). Writing $L_{\pm\pm}=x_1\pm x_2\sqrt2\pm x_3\sqrt3$ and starting from $V_0=\Q^3$ ($q=4>3$) with the $4$-term circuit $L_{++}-L_{+-}-L_{-+}+L_{--}=0$, each descent step bounds a $T'$-unit ratio $\lambda=L_{i_1}/L_{i_2}$ and trace-descends to $K$-rational hyperplanes $W\subsetneq V$ with height parameter $Y_{k+1}\le\overline{Y}_{k+1}$. Depth-$1$ planes split into the three terminal degenerate subspaces $V_1=\{x_3=0\}$, $V_2=\{x_2=0\}$, $V_3=\{x_1=0\}$ ($q=2$, $\rho_S=1$, infinite families) and non-terminal planes such as $V'=\{x_1=x_3\}$ ($q=4>2$, arising from $\lambda=-(2+\sqrt3)$), which descend once more to $1$-dimensional terminal lines such as $V''_1=\Q\cdot(1,2,1)$ ($q=1$, $\rho_S=0$, isolated solutions). For a general decomposable form, inadmissible branches ($L_i|_V\equiv 0$) are discarded.}
\label{fig:descent-tree}
\end{figure}

\begin{lemma}\label{lem:tree}
Define $\overline Y_0=0$ and, for $0\le k\le m-2$ and $r=m-k$,
\begin{multline}\label{eq:Yrec}
  \overline Y_{k+1}=\overline Y_k+\log(2e)+e\Bigl(2\bigl(H(L)+\overline Y_k\bigr)+\log2\\
  +B_{\mathrm{unit}}\bigl(r,d_E,|D_E|,Q_{T'},2(r+1)(H(L)+\overline Y_k)+2r\log r\bigr)\Bigr),
\end{multline}
and $Y_{\max}=\overline Y_{m-1}$. There is a computable finite set $\cV=\{V_1,\dots,V_\kappa\}$ of terminal subspaces of $K^m$, each with an elimination matrix $M_{V_\ell}$ satisfying $h(1,M_{V_\ell})\le Y_{\max}$ and $H(L^{(V_\ell)})\le H(L)+Y_{\max}$, such that every solution of \eqref{eq:U} lies in $V_1\cup\dots\cup V_\kappa$.
\end{lemma}

\begin{proof}
Build a rooted tree with root $K^m$ (Figure~\ref{fig:descent-tree}). At a node $V$ of depth $k$: if $V$ is not $F$-admissible, discard it (since $b\ne0$, it contains no solution of \eqref{eq:U}); if it is terminal, keep it as a leaf; otherwise its children are the members of $\cW(V)$ from Lemma~\ref{lem:descentstep}. By induction on the depth, a node of depth $k$ has parameter $Y_k\le\overline Y_k$ (the quantity of Lemma~\ref{lem:flag} for its flag). Since $B_{\mathrm{unit}}$ is non-decreasing in its last argument, Lemma~\ref{lem:flag} and \eqref{eq:yK} show that each child has parameter at most $Y_k+\log2+h(\by_K)\le\overline Y_{k+1}$. Every admissible line is terminal, so the tree has depth at most $m-1$. By Lemma~\ref{lem:descentstep} and induction on the depth, every solution of \eqref{eq:U} lies in a leaf. The set $T'$ does not change along the tree, because Lemma~\ref{lem:Tprime} concerns the original factors $L_i$.
\end{proof}

Lemma~\ref{lem:tree} is an effective form of a theorem of Evertse and Gy\H{o}ry~\cite[Theorem~3]{EvertseGyory1988}, who proved, ineffectively, that the solutions lie in finitely many admissible subspaces of the corresponding kind.

\section{Terminal subspaces}\label{sec:terminal}

\subsection{The \'etale algebra of a terminal subspace}

\begin{lemma}\label{lem:etale}
Let $V\subseteq K^m$ be terminal of dimension $r$, with elimination matrix $M_V$ from Lemma~\ref{lem:tree}, so that $\bx=M_V\bz$ with $\bz\in K^r$ for $\bx\in V$. Let $\theta\in\cO_E$ be an algebraic integer with $E=K(\theta)$, and put
\begin{equation}\label{eq:HPhi}
  H_\Phi(V)=3e\,H(L^{(V)})+e(e-1)\,h(\theta)+\log e .
\end{equation}
\begin{enumerate}
\item One can compute subfields $K\subseteq K_1,\dots,K_s\subseteq E$ with $\sum_j[K_j:K]=r$, integers $n'_j\ge1$ with $\sum_jn'_j[K_j:K]=n$, a constant $c'_V\in K^\times$ and a $K$-linear isomorphism $\Phi_V\colon V\to A_V=K_1\times\dots\times K_s$ such that
\begin{equation}\label{eq:normproduct}
  F(\bx)=c'_V\prod_{j=1}^s\Nm_{K_j/K}\bigl(\Phi_V(\bx)_j\bigr)^{n'_j}\qquad(\bx\in V).
\end{equation}
Identifying $A_V\otimes_KE\cong E^r$ via the $K$-embeddings of each $K_j$ into $E$, every row of the matrix of $\Phi_V\otimes_KE$ in the coordinates $\bz$ has affine height at most $H_\Phi(V)$. The matrix of $\Phi_V^{-1}\otimes_KE\colon E^r\to E^m$ (with respect to the same basis of $A_V\otimes_KE$ and the standard basis of $E^m$) has affine height $h(1,\Phi_V^{-1})\le(\frac r2+1)\log r+Y_{\max}+rH_\Phi(V)$, and $h(c'_V)\le h(c)+n\bigl(H(L^{(V)})+H_\Phi(V)\bigr)$.
\item Let $\Lambda_V=\Phi_V(V\cap\OKS^m)$, let $S_j$ be the set of places of $K_j$ above $S$, and put $H_\omega=\log e+e(e-1)h(\theta)$. There is a computable integer $D_V\ge1$, satisfying
\begin{equation}\label{eq:logDV}
  \log D_V\le r^2d_KH_\Phi(V)+d_K(r\log r+2r^2H_\omega)+mrd_K\bigl(\log r+h(1,\Phi_V^{-1})+rH_\omega\bigr),
\end{equation}
such that
\begin{equation}\label{eq:lattice}
  D_V\prod_j\cO_{K_j,S_j}\subseteq\Lambda_V\subseteq D_V^{-1}\prod_j\cO_{K_j,S_j}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) In the coordinates $\bz$, the restriction $L_i|_V$ is the linear form $L_i^{(V)}\cdot\bz$. Choose representatives $\phi_1,\dots,\phi_r$ of the $r$ proportionality classes among the $L_i^{(V)}$. They form a basis of $(V\otimes_KE)^*$, and
\[
  F|_V=c_V\prod_{k=1}^r\phi_k^{n_k},\qquad c_V\in E^\times,\quad \textstyle\sum_kn_k=n,
\]
where $n_k$ is the size of the $k$-th class. Since $F|_V$ has coefficients in $K$ and $E[z_1,\dots,z_r]$ is a unique factorization domain, $G$ permutes the lines $E\phi_1,\dots,E\phi_r$ and preserves the multiplicities. Let $\Omega_1,\dots,\Omega_s$ be the $G$-orbits, pick $k_j\in\Omega_j$, let $n'_j=n_{k_j}$, let $H_j\le G$ be the stabilizer of the line $E\phi_{k_j}$, and let $K_j=E^{H_j}$, so $[K_j:K]=|\Omega_j|$.

For $\sigma\in H_j$ write $\sigma(\phi_{k_j})=\chi_j(\sigma)\phi_{k_j}$ with $\chi_j(\sigma)\in E^\times$. Then $\chi_j(\sigma\tau)=\chi_j(\sigma)\,\sigma(\chi_j(\tau))$, so $\chi_j$ is a $1$-cocycle of $H_j=\Gal(E/K_j)$. We split it explicitly, as in the proof of Hilbert's Theorem~90. By Dedekind's independence of characters, the $K_j$-linear map $\sum_{\tau\in H_j}\chi_j(\tau)\tau$ is nonzero, so it is nonzero on some $\theta^a$ with $0\le a<e$; put
\[
  \beta_j=\sum_{\tau\in H_j}\chi_j(\tau)\,\tau(\theta^a)\ne0 .
\]
For $\sigma\in H_j$, $\sigma(\beta_j)=\sum_\tau\chi_j(\sigma)^{-1}\chi_j(\sigma\tau)\,\sigma\tau(\theta^a)=\chi_j(\sigma)^{-1}\beta_j$. Hence $\widetilde\phi_j=\beta_j\phi_{k_j}$ is fixed by $H_j$, that is, it has coefficients in $K_j$, and its $G$-conjugates are nonzero multiples of the $\phi_k$ with $k\in\Omega_j$. Therefore $\prod_{\tau\in G/H_j}\tau(\widetilde\phi_j(\bz))=\Nm_{K_j/K}(\widetilde\phi_j(\bz))$. Put $\Phi_V(\bx)=(\widetilde\phi_1(\bz),\dots,\widetilde\phi_s(\bz))$ for $\bx=M_V\bz$. Comparing with the factorization of $F|_V$ gives \eqref{eq:normproduct} with some $c'_V\in E^\times$; since both sides are nonzero and $G$-invariant, $c'_V\in K^\times$. The base change $\Phi_V\otimes_KE$ has as coordinates the conjugates $\tau(\widetilde\phi_j)$, which are nonzero multiples of the basis $\phi_1,\dots,\phi_r$, so $\Phi_V$ is an isomorphism.

\emph{Heights.} Each $\chi_j(\sigma)$ is the quotient of a nonzero coefficient of $\sigma(\phi_{k_j})$ by the same coefficient of $\phi_{k_j}$, so $h(\chi_j(\sigma))\le2H(L^{(V)})$. By Proposition~\ref{prop:heights}(1), each term of $\beta_j$ has height at most $2H(L^{(V)})+(e-1)h(\theta)$, so $h(\beta_j)\le\log e+e\bigl(2H(L^{(V)})+(e-1)h(\theta)\bigr)$, as $|H_j|\le e$. The row $\tau(\widetilde\phi_j)=\tau(\beta_j)\,\tau(\phi_{k_j})$ therefore has affine height at most $h(\beta_j)+H(L^{(V)})\le H_\Phi(V)$. Let $P\in M_{r\times r}(E)$ be the matrix of $\Phi_V\otimes_KE$ in the coordinates $\bz$; Proposition~\ref{prop:heights}(2) bounds the inverse matrix $P^{-1}$ by $\frac r2\log r+rH_\Phi(V)$, and composing with $M_V$ (Lemma~\ref{lem:tree}) adds at most $\log r+Y_{\max}$. Finally, every $L_i^{(V)}$ in the class of $\tau(\phi_{k_j})$ equals $\xi_i^{-1}\tau(\widetilde\phi_j)$ with $\xi_i\in E^\times$ a quotient of two coefficients, so $h(\xi_i)\le H(L^{(V)})+H_\Phi(V)$; comparing the two factorizations gives $c'_V=c\prod_{i=1}^n\xi_i^{-1}$ and the bound for $h(c'_V)$.

(2) \emph{Upper inclusion.} For $\bx=M_V\bz\in V\cap\OKS^m$, the vector $\bz$ is a subvector of $\bx$ (Lemma~\ref{lem:flag}), so $\bz\in\OKS^r$. An algebraic number $a$ of degree $\delta$ becomes an algebraic integer after multiplication by the leading coefficient of its minimal polynomial over $\Z$, which is at most $\exp(\delta h(a))$. Applying this to the $r$ entries of each row $\widetilde\phi_j$ of the matrix of $\Phi_V$ in the coordinates $\bz$, which lie in $K_j$, and using $\sum_j[K_j:\Q]=rd_K$, gives an integer $D_{\mathrm{den}}\ge1$ with $\log D_{\mathrm{den}}\le r^2d_KH_\Phi(V)$ and $D_{\mathrm{den}}\Lambda_V\subseteq\prod_j\cO_{K_j,S_j}$.

\emph{Lower inclusion.} For each $j$ with $r_j=[K_j:K]$, choose a $K$-basis $\omega_{j,1},\dots,\omega_{j,r_j}$ of $K_j$ among the algebraic integers $\Tr_{E/K_j}(\theta^a)$ ($0\le a<e$), which span $K_j$ over $K$. By Proposition~\ref{prop:heights}(1), $h(\omega_{j,a})\le\log e+e(e-1)h(\theta)=H_\omega$. The relative discriminant $\delta_j=\det(\tau(\omega_{j,a}))^2\in\cO_K\setminus\{0\}$ (where $\tau$ runs over the $r_j$ $K$-embeddings of $K_j$ into $E$) satisfies $h(\delta_j)\le r_j\log r_j+2r_j^2H_\omega$ by Proposition~\ref{prop:heights}(1)--(2), since each row of $(\tau(\omega_{j,a}))$ has affine height at most $r_jH_\omega$. By the dual-basis argument, $\cO_{K_j,S_j}\subseteq\delta_j^{-1}\sum_a\OKS\,\omega_{j,a}$, and $\delta_j$ divides $\Nm_{K/\Q}(\delta_j)$ in $\cO_K$; since $\log|\Nm_{K/\Q}(\delta_j)|\le d_Kh(\delta_j)$, the integer $D_{\mathrm{disc}}=\prod_j|\Nm_{K/\Q}(\delta_j)|$ satisfies $D_{\mathrm{disc}}\cO_{K_j,S_j}\subseteq\sum_a\OKS\,\omega_{j,a}$ and $\log D_{\mathrm{disc}}\le d_K(r\log r+2r^2H_\omega)$. Finally, each vector $\Phi_V^{-1}(0,\dots,\omega_{j,a},\dots,0)\in K^m$ has affine height at most $\log r+h(1,\Phi_V^{-1})+rH_\omega$ (as $\omega_{j,a}$ enters $\Phi_V^{-1}\otimes_KE$ through its $r_j\le r$ conjugates). Clearing the denominators of all $mr$ coordinates in $K$ gives an integer $D_{\mathrm{inv}}\ge1$ with $\log D_{\mathrm{inv}}\le mrd_K(\log r+h(1,\Phi_V^{-1})+rH_\omega)$ and $D_{\mathrm{disc}}D_{\mathrm{inv}}\prod_j\cO_{K_j,S_j}\subseteq\Lambda_V$. Setting $D_V=D_{\mathrm{den}}D_{\mathrm{disc}}D_{\mathrm{inv}}$ yields \eqref{eq:logDV} and \eqref{eq:lattice}.
\end{proof}

\begin{definition}\label{def:rho}
For a terminal subspace $V$ with \'etale algebra $A_V=\prod_jK_j$ as in Lemma~\ref{lem:etale}, put
\[
  \rho_S(V)=\sum_{j=1}^s\bigl(|M_{K_j}^\infty|+|S_j|-1\bigr)-\bigl(|M_K^\infty|+|S|-1\bigr)\ \ge0 .
\]
Call $V$ \emph{$(F,S)$-degenerate} if $\rho_S(V)>0$, and call $F$ \emph{$(K,S)$-non-degenerate} if $K^m$ contains no $(F,S)$-degenerate terminal subspace. The same rank appears, as $\rho_{B,S}$ for the algebra $B=A_V$, in the ineffective count of solutions by Evertse and Gy\H{o}ry~\cite[\S2, Corollary~4]{EvertseGyory1997}.
\end{definition}

The inequality $\rho_S(V)\ge0$ holds because each place of $M_K^\infty\cup S$ extends to $K_j$. If $|M_K^\infty|+|S|=1$ (that is, $S=\emptyset$ and $K$ is $\Q$ or imaginary quadratic), then $\rho_S(V)=0$ if and only if every $K_j$ is $\Q$ or imaginary quadratic. If $|M_K^\infty|+|S|\ge2$, then $s\ge2$ forces $\rho_S(V)\ge|M_K^\infty|+|S|-1>0$, so $\rho_S(V)=0$ if and only if $s=1$ and every place of $M_K^\infty\cup S$ has a unique extension to $K_1$. Comparing local degrees, the latter means that $K_1=K$, or that $K$ is totally real, $K_1/K$ is a totally imaginary quadratic extension, and no place of $S$ splits in $K_1$.

Definition~\ref{def:rho} is a criterion for a fixed $S$. Its relation to the criterion of Evertse and Gy\H{o}ry, which is uniform over all rings, is as follows: $F$ is $(K,S)$-non-degenerate for every finite $S$ if and only if $F$ has no terminal subspace of dimension at least $2$ (for such a $V$, $\rho_S(V)>0$ once $S$ contains a prime that splits completely in $E$). By Theorem~\ref{thm:decomposable} and Lemma~\ref{lem:units}, this is equivalent to the finiteness of the solutions of $F(\bx)=b$ over every $\OKS$ and for every $b$. Indeed, if $\rho_S(V)>0$ for a terminal $V$, take $\bx_0\in V\cap\OKS^m$ with $F(\bx_0)\ne0$ and $b=F(\bx_0)$; then $\Phi_V^{-1}(\Phi_V(\bx_0)\,\cU_V^{(1)})$ (with $\cU_V^{(1)}$ as in Lemma~\ref{lem:units} below) is an infinite set of solutions. Every $\OKS$ is finitely generated over $\Z$, and every subring of $K$ finitely generated over $\Z$ lies in some $\OKS$. So finiteness over every $\OKS$ is the same as finiteness over every such subring, and Evertse and Gy\H{o}ry~\cite[Theorem~1]{EvertseGyory1988} show that the latter holds if and only if, for every $F$-admissible subspace $V$ with $\dim V\ge2$, the restrictions to $V$ of some three or more of the $L_i$ are pairwise linearly independent but linearly dependent. For a fixed $S$ the two notions differ: $x_1x_2=6$ has finitely many solutions in $\Z^2$ but infinitely many in $\Z[\frac12]^2$. For norm forms, Evertse and Gy\H{o}ry also treat a fixed ring~\cite[Theorem~6]{EvertseGyory1988} (see Section~\ref{sec:intro}).

\subsection{Units and fundamental domains}

\begin{lemma}\label{lem:units}
Keep the notation of Lemma~\ref{lem:etale} for a terminal $V$, and let
\begin{gather*}
  \cU_V=\Bigl\{\bu\in\prod_j\cO_{K_j,S_j}^\times:\ \bu\Lambda_V=\Lambda_V\Bigr\},\\
  \psi_V\colon\cU_V\to\OKS^\times,\ \ \bu\mapsto\prod_j\Nm_{K_j/K}(u_j)^{n'_j},\qquad \cU_V^{(1)}=\ker\psi_V .
\end{gather*}
\begin{enumerate}
\item $\cU_V$ is a computable subgroup of finite index of $\prod_j\cO_{K_j,S_j}^\times$; it contains the congruence subgroup of elements $\equiv1\bmod D_V^2$, of index at most $D_V^{2rd_K}$; and $\rank\cU_V^{(1)}=\rho_S(V)$. Writing $\rho_{\mathrm{tot}}=\sum_{j=1}^s(|M_{K_j}^\infty|+|S_j|-1)$, one can compute its finite torsion subgroup $\cU_V^{\mathrm{tors}}$ together with a bounded-height $\Z$-basis $\boldsymbol{\beta}_1,\dots,\boldsymbol{\beta}_{\rho_{\mathrm{tot}}}\in\cU_V$ of a free complement ($\cU_V=\cU_V^{\mathrm{tors}}\times\bigoplus_a\Z\boldsymbol{\beta}_a$).
\item There are finitely many computable $\by^{(\nu)}\in\Lambda_V$ of effectively bounded height (see \eqref{eq:Bfund} below), each of the form $\Phi_V(\bx)$ for a solution $\bx$ of \eqref{eq:U}, such that every $\by=\Phi_V(\bx)$ with $\bx$ a solution of \eqref{eq:U} in $V$ lies in some $\by^{(\nu)}\cU_V$; conversely every element of $\by^{(\nu)}\cU_V$ is $\Phi_V$ of a solution of \eqref{eq:U}.
\item For each $\nu$ put $w_\nu=b^{-1}F(\Phi_V^{-1}(\by^{(\nu)}))\in\OKS^\times$. The set $\Phi_V^{-1}(\by^{(\nu)}\cU_V)$ contains a solution of \eqref{eq:E} if and only if $w_\nu^{-1}\in\psi_V(\cU_V)$, which is decidable; in that case its solutions of \eqref{eq:E} form one coset $\Phi_V^{-1}(\tilde\by^{(\nu)}\cU_V^{(1)})$ with a computable representative $\tilde\by^{(\nu)}$ of effectively bounded height, and one can compute the finite torsion subgroup of $\cU_V^{(1)}$ together with a bounded-height $\Z$-basis of a free complement in $\cU_V^{(1)}$.
\item If $\rho_S(V)=0$ and $\bx\in V\cap\OKS^m$ solves \eqref{eq:E}, then $\by=\Phi_V(\bx)$ satisfies
\begin{equation}\label{eq:nondeg-y}
  \sum_{j=1}^s [K_j:K]\,h(y_j)\le r^2\bigl(2h(b)+2h(c'_V)+n\log D_V\bigr)+r\log D_V .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,lab/.style={font=\footnotesize},tiny/.style={font=\scriptsize}]
\begin{scope}[shift={(0,0)}]
  \node[font=\footnotesize\bfseries] at (0,3.02) {Fundamental domain (Lemma~\ref{lem:units}(2))};
  \draw[black!40,rounded corners=2.5pt] (-3.55,-2.68) rectangle (3.55,2.76);
  \begin{scope}[x=1.10cm,y=1.04cm]
    \clip (-3.14,-2.48) rectangle (3.14,2.56);
    \draw[newgreen!70!black,dashed,line width=0.8pt] (-1.82,-1.34) rectangle (1.82,1.34);
    \fill[newgreen!16] (-1.261,-0.345) -- (0.199,-0.728) -- (1.261,0.345) -- (-0.199,0.728) -- cycle;
    \draw[newgreen!90!black,line width=0.9pt] (-1.261,-0.345) -- (0.199,-0.728) -- (1.261,0.345) -- (-0.199,0.728) -- cycle;
    \draw[->,black!38,line width=0.5pt] (-3.02,0) -- (3.02,0);
    \draw[->,black!38,line width=0.5pt] (0,-2.02) -- (0,2.24);
    \foreach \x/\y in {-2.079/0.996,-1.239/1.226,0.443/1.686,1.283/1.915,-2.3/0.153,-0.619/0.613,0.221/0.843,1.902/1.302,-1.681/-0.46,-0.841/-0.23,0.841/0.23,1.681/0.46,-1.902/-1.302,-0.221/-0.843,0.619/-0.613,2.3/-0.153,-1.283/-1.915,-0.443/-1.686,1.239/-1.226,2.079/-0.996}{
      \fill[priorgreen,draw=black!45,line width=0.35pt] (\x,\y) circle (1.7pt);
    }
    \foreach \x/\y in {-1.858/1.839,-0.398/1.456,-1.46/0.383,1.062/1.073,-2.522/-0.689,0.0/0.0,2.522/0.689,-1.062/-1.073,1.46/-0.383,0.398/-1.456,1.858/-1.839}{
      \fill[newgreen,draw=black,line width=0.45pt] (\x,\y) circle (2.3pt);
    }
    \draw[->,newgreen!85!black,line width=1.15pt] (0,0) -- (1.460,-0.383);
    \draw[->,newgreen!85!black,line width=1.15pt] (0,0) -- (1.062,1.073);
    \fill[black] (2.143,0.586) circle (2.4pt);
    \node[rectangle,fill=black,draw=white,inner sep=0pt,minimum size=5.2pt,line width=0.5pt] at (-0.378,-0.103) {};
    \draw[->,black,line width=0.95pt] (2.100,0.630) .. controls (1.95,1.52) and (0.68,1.52) .. (-0.315,-0.010);
    \draw[black!70,densely dotted,line width=0.65pt] (-0.405,-0.195) .. controls (-0.50,-0.92) and (-0.76,-1.24) .. (-1.12,-1.39);
  \end{scope}
  \node[tiny,text=newgreen!80!black,anchor=north,inner sep=0.4pt] at (1.38,-0.78) {$\Log(g_1)$};
  \node[tiny,text=newgreen!80!black,anchor=west,inner sep=0.2pt] at (0.88,0.68) {$\Log(g_2)$};
  \node[tiny,text=newgreen!85!black,anchor=south,inner sep=0.6pt] at (-1.92,1.48) {$B_{\mathrm{fund}}(V)$};
  \node[tiny,text=newgreen!85!black,anchor=center] at (-0.42,0.31) {$\mathcal F$};
  \node[tiny,anchor=north west,inner sep=0.6pt] at (2.34,0.44) {$\Log(\by)$};
  \node[tiny,anchor=north,inner sep=0.4pt] at (-1.38,-1.46) {$\Log(\by^{(\nu)})$};
  \node[tiny,anchor=east,inner sep=0.4pt,text=black!85] at (3.44,1.72) {$-\Log(g_1g_2)$};
  \node[tiny,anchor=south west,fill=white,inner sep=1.5pt,align=left] at (-3.42,-2.58) {%
    \tikz[baseline=-2.6pt]\fill[priorgreen,draw=black!45,line width=0.35pt] (0,0) circle (1.7pt);\ $\Log(\cO_{K'}^\times)$\quad
    \tikz[baseline=-2.6pt]\fill[newgreen,draw=black,line width=0.45pt] (0,0) circle (2.3pt);\ $\Log(\cU^{\mathrm{cong}})$};
  \node[tiny,anchor=north east,text=black!65] at (3.44,2.66) {$\Sigma_0=\{t_1+t_2+t_3=0\}$};
\end{scope}

\begin{scope}[shift={(7.9,0)}]
  \node[font=\footnotesize\bfseries] at (0,3.02) {Norm-map fibers of $\psi_V$ (Lemma~\ref{lem:units}(3))};
  \draw[black!40,rounded corners=2.5pt] (-3.55,-2.68) rectangle (3.55,2.76);
  \begin{scope}[shift={(0.52,-0.04)}]
    \clip (-4.00,-2.54) rectangle (2.96,2.70);
    \draw[->,black!38,line width=0.5pt] (-2.38,0) -- (2.82,0);
    \draw[->,black!38,line width=0.5pt] (0,-1.92) -- (0,2.16);
    \begin{scope}
      \clip (-2.12,-1.68) rectangle (2.12,1.68);
      \draw[failred,dashed,line width=1.05pt] (-3.18,1.68) -- (2.12,-2.52);
      \draw[newgreen!70!black,line width=1.0pt] (-2.12,1.68) -- (2.12,-1.68);
      \draw[newgreen,line width=1.2pt] (0.00,1.68) -- (2.12,0.00);
    \end{scope}
    \foreach \i in {-2,-1,0,1,2}{
      \foreach \j in {-2,-1,0,1,2}{
        \pgfmathtruncatemacro{\mpar}{mod(abs(\i+\j),2)}
        \ifnum\mpar=0
          \fill[newgreen,draw=black,line width=0.45pt] (1.06*\i,0.84*\j) circle (2.3pt);
        \else
          \fill[white,draw=black!55,line width=0.5pt] (1.06*\i,0.84*\j) circle (1.9pt);
        \fi
      }
    }
    \node[rectangle,fill=newgreen,draw=black,inner sep=0pt,minimum size=5.5pt,line width=0.55pt] at (1.06,0.84) {};
    \draw[->,black,line width=1.0pt] (0.05,0.08) to[out=82,in=185] (0.95,0.83);
    \node[fill=white,inner sep=1.0pt,text=failred,font=\footnotesize\bfseries] at (-1.59,0.42) {$\emptyset$};
    \node[tiny,text=black!65,anchor=south east] at (2.88,0.06) {$m_1$};
    \node[tiny,text=black!65,anchor=west] at (0.08,2.12) {$m_2$};
    \node[tiny,anchor=center,inner sep=0.2pt] at (0.94,0.25) {$\Log(\bu^{(\nu)})$};
    \node[tiny,text=newgreen!85!black,anchor=south west,inner sep=0.6pt] at (0.96,1.06) {$\Log(\bu^{(\nu)}\cU_V^{(1)})$};
    \draw[newgreen!70!black,line width=0.5pt] (-1.59,1.26) -- (-1.82,2.00);
    \node[tiny,text=newgreen!80!black,anchor=south,inner sep=0.6pt] at (-2.04,2.02) {$\Log(\ker\psi_V)=\Log(\cU_V^{(1)})$};
    \draw[failred!75,line width=0.5pt] (-1.92,-0.41) -- (-0.82,-0.21);
    \node[tiny,text=failred,anchor=west,inner sep=0.4pt,align=left] at (-3.96,-0.48) {$w_{\nu'}^{-1}\notin\psi_V(\cU_V)$\\[-1pt](empty)};
  \end{scope}
  \node[tiny,anchor=south west,fill=white,inner sep=1.5pt,align=left] at (-3.42,-2.58) {%
    \tikz[baseline=-2.6pt]\fill[white,draw=black!55,line width=0.5pt] (0,0) circle (1.9pt);\ $\Log(\cO_K^\times\times\cO_K^\times)$\quad
    \tikz[baseline=-2.6pt]\fill[newgreen,draw=black,line width=0.45pt] (0,0) circle (2.3pt);\ $\Log(\cU_V)$};
\end{scope}
\end{tikzpicture}
\caption{Geometric mechanism of Lemma~\ref{lem:units}. \emph{Left:} Logarithmic trace-zero plane $\Sigma_0=\{t_1+t_2+t_3=0\}$ for the totally real cyclic cubic field $K'=\Q(2\cos(2\pi/7))$ (regulator $R_{K'}\approx 0.5255$), showing the full unit lattice $\Log(\cO_{K'}^\times)$ (pale dots), the index-$3$ sublattice $\Log(\cU^{\mathrm{cong}})\subset\Log(\cO_{K'}^\times)$ ($u\equiv 1\pmod{\mathfrak p_7}$, bold green dots, $60^\circ$ basis $\Log(g_1),\Log(g_2)$), the computable fundamental parallelogram $\mathcal F$ inside the height-$B_{\mathrm{fund}}(V)$ box, and the nearest-integer reduction $\Log(\by)\mapsto\Log(\by^{(\nu)})\in\mathcal F$ (black dot to black square). \emph{Right:} Norm-map fibers of $\psi_V(u_1,u_2)=u_1u_2$ for $F(x_1,x_2)=x_1^2-x_2^2=(x_1+x_2)(x_1-x_2)$ over $K=\Q(\sqrt2)$, where $u_1\equiv u_2\pmod{2\cO_K}$ gives the index-$2$ stabilizer $\cU_V=\{(m_1,m_2):m_1+m_2\in 2\Z\}$ in exponent coordinates $(m_1,m_2)$ modulo $\{\pm1\}$ inside $\cO_K^\times\times\cO_K^\times$. A coset survives for $F(\bx)=b$ if and only if $w_\nu^{-1}\in\psi_V(\cU_V)$ (bold green fiber $\Log(\bu^{(\nu)}\cU_V^{(1)})$ shifted from $\Log(\ker\psi_V)=\Log(\cU_V^{(1)})$ via Smith normal form, yielding the solution coset $\tilde{\by}^{(\nu)}\cU_V^{(1)}$ in $\Lambda_V$); otherwise its fiber misses $\cU_V$ completely (red dashed line for an unmatched index $\nu'$ with $w_{\nu'}^{-1}\notin\psi_V(\cU_V)$, empty).}
\label{fig:fundamental-domain}
\end{figure}

\begin{proof}
(1) If $u_j\equiv1\bmod D_V^2$ for all $j$, then by \eqref{eq:lattice} $(\bu-\mathbf1)\Lambda_V\subseteq D_V\prod_j\cO_{K_j,S_j}\subseteq\Lambda_V$, so $\bu\Lambda_V\subseteq\Lambda_V$; the same holds for $\bu^{-1}$, which also lies in the congruence subgroup. Its index is at most $\prod_j|(\cO_{K_j,S_j}/D_V^2)^\times|\le\prod_j\Nm_{K_j/\Q}(D_V)^2=D_V^{2rd_K}$. Membership in $\cU_V$ depends only on the action on the finite module $D_V^{-1}\prod_j\cO_{K_j,S_j}/D_V\prod_j\cO_{K_j,S_j}$, which contains $\Lambda_V/D_V\prod_j\cO_{K_j,S_j}$; a finite $\OKS$-generating set (pseudo-basis) of $V\cap\OKS^m$ is computed by Hermite normal form over $\OKS$~\cite[Chapter~1]{Cohen2000}, making membership in $\cU_V$ effectively testable.

Write $G_{\mathrm{tot}}=\prod_j\cO_{K_j,S_j}^\times$, $T_{\mathrm{tot}}=\prod_j\mu_{K_j}$ and $\rho_{\mathrm{tot}}=\sum_j\rho_j$, where $\rho_j=|M_{K_j}^\infty|+|S_j|-1$, and set $B_{\mathrm{gen}}(V,j):=B_{\mathrm{gen}}(K_j,S_j,D_V)$ from Lemma~\ref{lem:unitgens} in Appendix~\ref{app:units} (noting $|D_{K_j}|\le|D_E|$ for the subfields $K_j\subseteq E$ when bounding $B_{\mathrm{gen}}(V,j)$ via Lemma~\ref{lem:unitbounds}). That lemma computes $T_{\mathrm{tot}}$ and a bounded-height $\Z$-basis $\mathbf g_1,\dots,\mathbf g_{\rho_{\mathrm{tot}}}$ of $G_{\mathrm{tot}}/T_{\mathrm{tot}}$ (with heights at most $\rho_jB_{\mathrm{gen}}(K_j,S_j,1)\le\rho_jB_{\mathrm{gen}}(V,j)$ in component $j$). Testing all elements of $T_{\mathrm{tot}}$ yields $\cU_V^{\mathrm{tors}}=\cU_V\cap T_{\mathrm{tot}}$. The projection $\Lambda_{\mathrm{free}}\subseteq\Z^{\rho_{\mathrm{tot}}}$ of $\cU_V$ into $G_{\mathrm{tot}}/T_{\mathrm{tot}}$ is the preimage of a subgroup of a finite quotient of order at most $D_V^{2rd_K}$; Hermite normal form gives a $\Z$-basis $\mathbf v_1,\dots,\mathbf v_{\rho_{\mathrm{tot}}}$ of $\Lambda_{\mathrm{free}}$ with integer entries in $[0,D_V^{2rd_K}]$. For each $a$, testing the finitely many $\boldsymbol{\tau}_a\in T_{\mathrm{tot}}$ finds a torsion lift making $\boldsymbol{\beta}_a=\boldsymbol{\tau}_a\prod_i\mathbf g_i^{v_{a,i}}$ lie in $\cU_V$. Because roots of unity have height $0$, each $\boldsymbol{\beta}_a$ satisfies
\[
  \max_j h(\beta_{a,j})\le H_{\cU}:=D_V^{2rd_K}\max_j\rho_j^2B_{\mathrm{gen}}(V,j),
\]
and $\cU_V=\cU_V^{\mathrm{tors}}\times\bigoplus_{a=1}^{\rho_{\mathrm{tot}}}\Z\boldsymbol{\beta}_a$. By Dirichlet's $S$-unit theorem, $\rank\cU_V=\rho_{\mathrm{tot}}$. For $\varepsilon\in\OKS^\times$ the diagonal element $(\varepsilon,\dots,\varepsilon)$ lies in $\cU_V$, because $\Lambda_V$ is an $\OKS$-module, and $\psi_V(\varepsilon,\dots,\varepsilon)=\varepsilon^n$. So $\psi_V(\cU_V)$ has finite index in $\OKS^\times$, and $\rank\cU_V^{(1)}=\rho_S(V)$.

(2) Let $\by=\Phi_V(\bx)$ come from a solution of \eqref{eq:U}. By \eqref{eq:normproduct}, $\prod_j\Nm_{K_j/K}(y_j)^{n'_j}\in(b/c'_V)\OKS^\times$, and by \eqref{eq:lattice}, $\ord_w(y_j)\ge-\ord_w(D_V)$ for every finite place $w\notin S_j$ of $K_j$. Taking $\ord_v$ at a finite $v\notin S$, where $f(w|v)$ denotes the residue degree of $w$ over $v$,
\[
  \sum_jn'_j\sum_{w\mid v}f(w|v)\ord_w(y_j)=\ord_v(b/c'_V).
\]
If $v\nmid D_V$ and $\ord_v(b/c'_V)=0$, all terms are non-negative, so all vanish. At the finitely many other $v$, the lower bounds and $\sum_jn'_j\sum_{w\mid v}[K_{j,w}:K_v]=n$ (local degrees) give, for every $j$ and $w\mid v$,
\[
  f(w|v)\,|\ord_w(y_j)|\le|\ord_v(b/c'_V)|+n\,\ord_v(D_V).
\]
Put
\[
  \log\Nm_{\mathrm{out}}(y_j)=-\sum_{w\notin M_{K_j}^\infty\cup S_j}\log|y_j|_w=\sum_{w\in M_{K_j}^\infty\cup S_j}\varepsilon_w\log|y_j|_w,
\]
where the second equality is the product formula. Since $v$ has at most $[K_j:K]\le r$ extensions to $K_j$, since $\sum_v|\ord_v(a)|\log\Nm\mathfrak p_v=\sum_{v\in M_K^0}|\log|a|_v|\le2d_Kh(a)$ for $a\in K^\times$, and since $\sum_v\ord_v(D_V)\log\Nm\mathfrak p_v=d_K\log D_V$, we obtain $|\log\Nm_{\mathrm{out}}(y_j)|\le M_{\mathrm{out}}(V)$ with
\begin{equation}\label{eq:Mout}
  M_{\mathrm{out}}(V)=r\,d_K\bigl(2h(b)+2h(c'_V)+n\log D_V\bigr).
\end{equation}

Let $\Log_j(a)=(\varepsilon_w\log|a|_w)_{w\in M_{K_j}^\infty\cup S_j}$ for $a\in K_j^\times$. By Lemma~\ref{lem:unitgens} in Appendix~\ref{app:units}, applied to $K'=K_j$ and $D=D_V$, there are $S_j$-units $g_{j,1},\dots,g_{j,\rho_j}$, all $\equiv1\bmod D_V^2$, multiplicatively independent, with $h(g_{j,\alpha})\le B_{\mathrm{gen}}(V,j)$. Their images under $\Log_j$ form a basis of the trace-zero hyperplane (Figure~\ref{fig:fundamental-domain}, left), and $\|\Log_j(g_{j,\alpha})\|_\infty\le2d_{K_j}h(g_{j,\alpha})$. Write $\Log_j(y_j)-\frac{\log\Nm_{\mathrm{out}}(y_j)}{\rho_j+1}\mathbf1=\sum_\alpha c_\alpha\Log_j(g_{j,\alpha})$ and let $[c_\alpha]$ be the nearest integer to $c_\alpha$. Then $y'_j=y_j\prod_\alpha g_{j,\alpha}^{-[c_\alpha]}$ satisfies, at every $w\in M_{K_j}^\infty\cup S_j$,
\[
  \bigl|\varepsilon_w\log|y'_j|_w\bigr|\le\frac{M_{\mathrm{out}}(V)}{\rho_j+1}+\rho_jd_{K_j}B_{\mathrm{gen}}(V,j),
\]
while $|y'_j|_w=|y_j|_w\le|D_V^{-1}|_w$ at the other places. Summing $\log^+$ over all places gives
\begin{equation}\label{eq:Bfund}
  h(y'_j)\le\frac{M_{\mathrm{out}}(V)}{d_{K_j}}+(\rho_j+1)\rho_jB_{\mathrm{gen}}(V,j)+\log D_V=:B_{\mathrm{fund}}(V,j),
\end{equation}
and the vector $\by'=(y'_j)_j$ lies in $\by\,\cU_V$, because the $g_{j,\alpha}$ lie in the congruence subgroup. Put $B_{\mathrm{fund}}(V)=\max_jB_{\mathrm{fund}}(V,j)$. If $\bu\in\cU_V$ and $\Phi_V^{-1}(\by)$ solves \eqref{eq:U}, then $\Phi_V^{-1}(\by\bu)\in V\cap\OKS^m$ because $\bu\Lambda_V=\Lambda_V$, and $F(\Phi_V^{-1}(\by\bu))=\psi_V(\bu)F(\Phi_V^{-1}(\by))\in b\,\OKS^\times$; so $\by'$ again comes from a solution of \eqref{eq:U}, and every element of $\by\,\cU_V$ does. Let the $\by^{(\nu)}$ be the elements of $\Lambda_V$ with $\max_jh(y_j)\le B_{\mathrm{fund}}(V)$ that come from solutions of \eqref{eq:U}; by Northcott's theorem they form a finite set, computable by testing each candidate up to the explicit upper bound $\overline B_{\mathrm{fund}}(V)\ge B_{\mathrm{fund}}(V)$ obtained from Lemma~\ref{lem:unitbounds} (using $|D_{K_j}|\le|D_E|$ as in Lemma~\ref{lem:unitgens}).

(3) For $\bu\in\cU_V$, $F(\Phi_V^{-1}(\by^{(\nu)}\bu))=b$ if and only if $\psi_V(\bu)=w_\nu^{-1}$ (Figure~\ref{fig:fundamental-domain}, right). Using part~(1) and the bounded-height $\Z$-basis of $\OKS^\times/\mu_K$ from Lemma~\ref{lem:unitgens} (height at most $B_K=\rho_KB_{\mathrm{gen}}(K,S,1)$, where $\rho_K=|M_K^\infty|+|S|-1$), we record $w_\nu^{-1}$ and the image under $\psi_V$ of each $\boldsymbol{\beta}_a$ and of a generating set $\boldsymbol{\eta}_1,\dots,\boldsymbol{\eta}_{s'}$ of $\cU_V^{\mathrm{tors}}$ ($s'\le s\le r$) in $\OKS^\times\cong\mu_K\times\Z^{\rho_K}$. Deciding whether $w_\nu^{-1}\in\psi_V(\cU_V)$ is then equivalent to solving an integer linear system $A_\psi\mathbf k=\mathbf t$ with $p'=\rank A_\psi=\rho_K+1$ rows and $q_\psi=\rho_{\mathrm{tot}}+s'+1\le\sum_j\rho_j+r+1$ columns (including $|\mu_K|\mathbf e_0$ for the torsion coordinate). By Lemma~\ref{lem:unit-system} in Appendix~\ref{app:units} (which combines Smith normal form with Cramer's rule and the $S$-regulator lower bound of Lemma~\ref{lem:unitgens}, with minor bound $\Xi$ as defined there), solvability is decidable, a solution $\bu^{(\nu)}\in\cU_V$ exists with explicit height bound giving $\tilde\by^{(\nu)}=\by^{(\nu)}\bu^{(\nu)}$ of height at most $B_{\mathrm{fund}}(V)+q_\psi(q_\psi+1)\Xi H_{\cU}$, and we compute the finite torsion subgroup $\cU_V^{(1),\mathrm{tors}}=\cU_V^{(1)}\cap\cU_V^{\mathrm{tors}}$ together with a $\Z$-basis of a free complement in $\cU_V^{(1)}$ of height at most $q_\psi^2\Xi H_{\cU}$.

(4) Suppose $\rho_S(V)=0$ and $\bx\in V\cap\OKS^m$ solves \eqref{eq:E}, with $\by=\Phi_V(\bx)\in\Lambda_V$. If $|M_K^\infty|+|S|=1$, then every $K_j$ is $\Q$ or imaginary quadratic, so $\rho_j=0$ for all $j$; in part~(2) the unit-reduction sum is empty, so $y'_j=y_j$ and \eqref{eq:Bfund} gives $h(y_j)\le M_{\mathrm{out}}(V)/d_{K_j}+\log D_V$. Multiplying by $[K_j:K]=d_{K_j}/d_K$ and summing over $j=1,\dots,s$ (with $s\le r$ and $\sum_j[K_j:K]=r$) yields \eqref{eq:nondeg-y}. Otherwise $|M_K^\infty|+|S|\ge2$, so $s=1$, $[K_1:K]=r\le2$, $rn'_1=n$, and every $v\in M_K^\infty\cup S$ has a unique extension $w(v)$ to $K_1$. From \eqref{eq:normproduct}, $\Nm_{K_1/K}(y_1)^{n'_1}=b/c'_V$; by the local norm formula, $|y_1|_{w(v)}^{\varepsilon_{w(v)}n'_1}=|b/c'_V|_v^{\varepsilon_v}$ for $v\in M_K^\infty\cup S$, while $|y_1|_w\le|D_V^{-1}|_w$ for all finite $w\notin S_1$ by \eqref{eq:lattice}. Summing $\varepsilon_w\log^+|y_1|_w$ over all $w\in M_{K_1}$ gives
\[
  d_{K_1}h(y_1)\le\frac{d_K}{n'_1}h(b/c'_V)+d_{K_1}\log D_V .
\]
Dividing by $d_{K_1}=rd_K$ (with $rn'_1=n$) yields $h(y_1)\le\frac1n\bigl(h(b)+h(c'_V)\bigr)+\log D_V$, and multiplying by $[K_1:K]=r$ again gives \eqref{eq:nondeg-y}.
\end{proof}

\subsection{The structure theorem}

\begin{theorem}[Decomposable form equations]\label{thm:decomposable}
Let $F$ be a full-rank decomposable form as in \eqref{eq:F} and $b\in K^\times$. One can compute finitely many terminal subspaces $V_1,\dots,V_\kappa$ of dimensions $r_\ell=\dim_KV_\ell$ with the data $\Phi_{V_\ell}$, $\cU_{V_\ell}$, $\cU^{(1)}_{V_\ell}$ of Lemmas~\ref{lem:etale} and~\ref{lem:units}, and finitely many representatives $\by^{(\ell,\nu)},\tilde\by^{(\ell,\nu)}\in\Lambda_{V_\ell}$ of effectively bounded height, such that
\[
  \{\bx:\ F(\bx)\in b\,\OKS^\times\}=\bigcup_{\ell,\nu}\Phi_{V_\ell}^{-1}\bigl(\by^{(\ell,\nu)}\cU_{V_\ell}\bigr),\qquad
  \{\bx:\ F(\bx)=b\}=\bigcup_{\ell,\nu}{}'\,\Phi_{V_\ell}^{-1}\bigl(\tilde\by^{(\ell,\nu)}\cU^{(1)}_{V_\ell}\bigr),
\]
where $\bx$ ranges over $\OKS^m$ and the primed union runs over the pairs $(\ell,\nu)$ for which $\tilde\by^{(\ell,\nu)}$ is defined (Lemma~\ref{lem:units}(3)). Each group $\cU_{V_\ell}$ and $\cU^{(1)}_{V_\ell}$ is given by torsion generators and a $\Z$-basis of bounded height of its free part, and $\rank\cU^{(1)}_{V_\ell}=\rho_S(V_\ell)$. In particular, if $F$ is $(K,S)$-non-degenerate, then every solution of $F(\bx)=b$ satisfies $h(1,\bx)\le B_{\mathrm{DF}}$ with
\begin{equation}\label{eq:BDF}
  B_{\mathrm{DF}}=\max_\ell\Bigl(\log r_\ell+h(1,\Phi_{V_\ell}^{-1})+r_\ell^2\bigl(2h(b)+2h(c'_{V_\ell})+n\log D_{V_\ell}\bigr)+r_\ell\log D_{V_\ell}\Bigr),
\end{equation}
which is bounded above by an explicit affine-linear function of $Q_S$ and $h(b)$ with coefficients depending only on $K$ and $F$ (taking the maximum to be $0$ if there are no terminal subspaces); under the same non-degeneracy hypothesis, every class of solutions of $F(\bx)\in b\,\OKS^\times$ modulo $\OKS^\times$ has a representative of height effectively bounded affine-linearly in $h(b)$.
\end{theorem}

\begin{proof}
\emph{The decompositions.} Lemma~\ref{lem:tree} gives the terminal subspaces $V_1,\dots,V_\kappa$, and Lemmas~\ref{lem:etale} and~\ref{lem:units} yield both displayed decompositions together with the torsion and bounded-height free generators of $\cU_{V_\ell}$ and $\cU^{(1)}_{V_\ell}$.

\emph{Height bound for \eqref{eq:E}.} Suppose $F$ is $(K,S)$-non-degenerate, so $\rho_S(V_\ell)=0$ for all $\ell$, and let $\bx\in V_\ell\cap\OKS^m$ solve \eqref{eq:E}, with $\by=\Phi_{V_\ell}(\bx)$. Write $A_{V_\ell}=\prod_{j=1}^{s_\ell}K_{\ell,j}$; in $A_{V_\ell}\otimes_KE\cong E^{r_\ell}$, the conjugate vector $\mathbf v$ of $\by$ has $[K_{\ell,j}:K]$ coordinates of height $h(y_j)$ for each $j$, so Proposition~\ref{prop:heights}(1) and Lemma~\ref{lem:units}(4) give
\[
  h(1,\mathbf v)\le\sum_{j=1}^{s_\ell}[K_{\ell,j}:K]\,h(y_j)\le r_\ell^2\bigl(2h(b)+2h(c'_{V_\ell})+n\log D_{V_\ell}\bigr)+r_\ell\log D_{V_\ell}.
\]
Since $\bx=(\Phi_{V_\ell}^{-1}\otimes_KE)\mathbf v$ and $\Phi_{V_\ell}^{-1}\otimes_KE$ has $r_\ell$ columns and affine height $h(1,\Phi_{V_\ell}^{-1})$, Proposition~\ref{prop:heights}(2) gives $h(1,\bx)\le B_{\mathrm{DF}}$ as in \eqref{eq:BDF}. By Lemma~\ref{lem:Tprime}(2), Theorem~\ref{thm:sunit} and Lemma~\ref{lem:tree}, $Q_{T'}$ and $Y_{\max}$ are bounded above by explicit affine-linear functions of $Q_S$ and $h(b)$ with coefficients depending only on $K$ and $F$; by Lemma~\ref{lem:etale} (including \eqref{eq:logDV}), $H_\Phi(V_\ell)$, $h(1,\Phi_{V_\ell}^{-1})$, $h(c'_{V_\ell})$ and $\log D_{V_\ell}$ are all bounded above by explicit affine-linear functions of $Y_{\max}$ (with $r_\ell\le m$), so $B_{\mathrm{DF}}$ is bounded above by an explicit affine-linear function of $Q_S$ and $h(b)$ with explicit coefficients depending only on $K$ and $F$.

\emph{Height bound modulo $S$-units for \eqref{eq:U}.} Let $\bx\in\OKS^m$ solve $F(\bx)=bw$ with $w\in\OKS^\times$, and let $g_1,\dots,g_{\rho_K}$ ($\rho_K=|M_K^\infty|+|S|-1$) be the bounded-height $\Z$-basis of $\OKS^\times/\mu_K$ from Lemma~\ref{lem:unitgens} (height at most $B_K=\rho_KB_{\mathrm{gen}}(K,S,1)$). Writing $w=\zeta_0\prod_ig_i^{a_i}$ ($\zeta_0\in\mu_K$, $a_i\in\Z$) and putting $u_0=\prod_ig_i^{\lfloor a_i/n\rfloor}\in\OKS^\times$, the $\OKS^\times$-equivalent solution $\bx'=u_0^{-1}\bx\in\OKS^m$ satisfies $F(\bx')=bw'$ with $w'=\zeta_0\prod_ig_i^{a_i-n\lfloor a_i/n\rfloor}$ and $h(w')\le(n-1)\rho_KB_K$. Applying \eqref{eq:BDF} to $F(\bx')=bw'$ (whose right-hand side has height at most $h(b)+(n-1)\rho_KB_K$) bounds $h(1,\bx')$ explicitly and affine-linearly in $h(b)$.
\end{proof}

The first decomposition in Theorem~\ref{thm:decomposable} is an effective form of Gy\H{o}ry's theorem~\cite[Theorem~1]{Gyory1993} that the solutions of \eqref{eq:U} form finitely many families; our group $\cU_V$ plays the role of the group $U_{\mathcal M,B}$ of~\cite[(1.11)]{EvertseGyory1997}, the stabilizer of the module in the units of the algebra, and Evertse and Gy\H{o}ry~\cite[Theorem~1]{EvertseGyory1997} bound the number of families.

\section{Norm form equations}\label{sec:normforms}

For norm forms the terminal subspaces are the subspaces $\mu M'$ of Schmidt's criterion (the $\Q$-spans of his full modules).

\begin{lemma}\label{lem:fullmodule}
Let $L/K$ have degree $n$, let $E$ be its Galois closure over $K$, let $\cM=K\alpha_1+\dots+K\alpha_m\subseteq L$, and let $F(\bx)=\Nm_{L/K}(x_1\alpha_1+\dots+x_m\alpha_m)$. A nonzero $K$-subspace $V\subseteq\cM$ of dimension $r$ is terminal if and only if $V=\mu M'$ for some $\mu\in V\setminus\{0\}$ and some subfield $K\subseteq M'\subseteq L$ with $[M':K]=r$.
\end{lemma}

\begin{proof}
The linear factors of $F|_V$ are the restrictions $\sigma|_V$, $\sigma\in\Emb_K(L,E)$; none vanishes, since $V\subseteq L$ is nonzero, so every nonzero $V$ is admissible. If $V=\mu M'$, then $\sigma|_V$ and $\tau|_V$ are proportional if and only if $\sigma(\mu x)/\sigma(\mu)$ and $\tau(\mu x)/\tau(\mu)$ agree for $x\in M'$, that is, if and only if $\sigma|_{M'}=\tau|_{M'}$; there are $[M':K]=r$ such restrictions, so $V$ is terminal. Conversely, let $V$ be terminal, pick $\mu\in V\setminus\{0\}$ and put $W=\mu^{-1}V\ni1$. Since $\sigma(1)=\tau(1)$, proportionality on $W$ is equality on $W$, and equality on $W$ is equality on the field $M'=K(W)$. So $M'$ has exactly $r$ embeddings into $E$, hence $[M':K]=r=\dim_KW$, and $W=M'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:normform}]
The $E$-linear map $L\otimes_KE\to E^n$, $a\otimes\lambda\mapsto(\lambda\sigma(a))_{\sigma\in\Emb_K(L,E)}$, is an isomorphism (by Dedekind's independence of characters). Since $\alpha_1,\dots,\alpha_m$ are $K$-linearly independent in $L$, their images in $E^n$ are $E$-linearly independent, so the linear factors $\sum_{j=1}^m\sigma(\alpha_j)X_j$ span $(E^m)^*$; hence the norm form has full rank.

Apply Theorem~\ref{thm:decomposable}. By Lemma~\ref{lem:fullmodule} each terminal subspace $V_\ell\subseteq\cM$ has the form $\mu M'_\ell$ for a subfield $K\subseteq M'_\ell\subseteq L$. Choosing as representative $\phi_{k_1}$ in Lemma~\ref{lem:etale}(1) the proportionality class of the inclusion $L\hookrightarrow E$, its stabilizer in $G=\Gal(E/K)$ is $\Gal(E/M'_\ell)$, while $G$ acts transitively on the $[M'_\ell:K]$ classes (they correspond to the $K$-embeddings of $M'_\ell$ into $E$); thus $s=1$, $K_{\ell,1}=E^{\Gal(E/M'_\ell)}=M'_\ell$, $n'_{\ell,1}=[L:M'_\ell]$, and $\rho_S(V_\ell)=\rho_S(M'_\ell)$. By construction in Lemma~\ref{lem:etale}(1), $\Phi_{V_\ell}\colon V_\ell\to M'_\ell$ is multiplication by a nonzero element $\beta_1\in E^\times$. Set $\mu_\ell=\Phi_{V_\ell}^{-1}(1)=\beta_1^{-1}\in V_\ell\setminus\{0\}\subseteq\cM$; then $\mu_\ell M'_\ell=V_\ell\subseteq\cM$ and $\Phi_{V_\ell}(\mu_\ell a)=a$ for every $a\in M'_\ell$, so $\Phi_{V_\ell}^{-1}(a)=\mu_\ell a$. Part~(2) of Theorem~\ref{thm:normform} is now the second decomposition of Theorem~\ref{thm:decomposable}, with $\cU^{(1)}_\ell=\cU^{(1)}_{V_\ell}$ and $\eta_{\ell,j}=\tilde\by^{(\ell,j)}\in M'_\ell$ inheriting the explicit height bound of Lemma~\ref{lem:units}(3); part~(1) is the non-degenerate height bound of Theorem~\ref{thm:decomposable}, taking $B_{\mathrm{NF}}$ to be this explicit affine-linear upper bound on $B_{\mathrm{DF}}$. This is the effective form of~\cite[Theorem~6]{EvertseGyory1988}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,lab/.style={font=\footnotesize},tiny/.style={font=\scriptsize}]
\coordinate (O) at (0.000,0.000);
\coordinate (X1) at (7.200,-1.650);
\coordinate (X2) at (-2.700,-1.350);
\coordinate (X3) at (0.000,3.720);
\coordinate (X12) at (4.500,-3.000);
\coordinate (X13) at (7.200,2.070);
\coordinate (X23) at (-2.700,2.370);

\fill[priorgreen!35] (O) -- (X1) -- (X12) -- (X2) -- cycle;
\fill[priorgreen!28] (O) -- (X1) -- (X13) -- (X3) -- cycle;
\fill[priorgreen!22] (O) -- (X2) -- (X23) -- (X3) -- cycle;
\draw[black!22,line width=0.45pt] (X1) -- (X12) -- (X2) (X1) -- (X13) -- (X3) (X2) -- (X23) -- (X3);

\draw[->,black!65,line width=0.7pt] (O) -- (7.680,-1.760) node[lab,anchor=west] {$x_1$};
\draw[->,black!65,line width=0.7pt] (O) -- (-3.000,-1.500) node[lab,anchor=east] {$x_2$};
\draw[->,black!65,line width=0.7pt] (O) -- (0.000,4.080) node[lab,anchor=south] {$x_3$};

\draw[newgreen,line width=1.15pt] (0.679,-0.156) -- (0.628,-0.193) -- (0.609,-0.238) -- (0.616,-0.289) -- (0.643,-0.344) -- (0.684,-0.403) -- (0.735,-0.464) -- (0.794,-0.526) -- (0.858,-0.590) -- (0.926,-0.655) -- (0.996,-0.721) -- (1.070,-0.787) -- (1.144,-0.853) -- (1.221,-0.920) -- (1.298,-0.987) -- (1.377,-1.054) -- (1.456,-1.121) -- (1.536,-1.189) -- (1.617,-1.256) -- (1.698,-1.324) -- (1.779,-1.392) -- (1.861,-1.460) -- (1.943,-1.528) -- (2.025,-1.596) -- (2.108,-1.664) -- (2.191,-1.733) -- (2.274,-1.801) -- (2.357,-1.869) -- (2.440,-1.937) -- (2.524,-2.006) -- (2.607,-2.074) -- (2.691,-2.142) -- (2.774,-2.211) -- (2.858,-2.279) -- (2.942,-2.348) -- (3.026,-2.416) -- (3.110,-2.485) -- (3.194,-2.553) -- (3.278,-2.622) -- (3.363,-2.690) -- (3.447,-2.759);
\draw[newgreen!75!black,densely dashed,line width=1.0pt] (-0.300,-0.150) -- (0.090,-0.283) -- (0.245,-0.362) -- (0.368,-0.434) -- (0.476,-0.503) -- (0.576,-0.569) -- (0.670,-0.635) -- (0.761,-0.699) -- (0.849,-0.763) -- (0.935,-0.827) -- (1.020,-0.890) -- (1.103,-0.953) -- (1.186,-1.016) -- (1.268,-1.078) -- (1.349,-1.140) -- (1.429,-1.202) -- (1.509,-1.265) -- (1.589,-1.327) -- (1.668,-1.388) -- (1.747,-1.450) -- (1.826,-1.512) -- (1.904,-1.574) -- (1.982,-1.636) -- (2.060,-1.697) -- (2.138,-1.759) -- (2.216,-1.820) -- (2.294,-1.882) -- (2.371,-1.943) -- (2.449,-2.005) -- (2.526,-2.066) -- (2.603,-2.128) -- (2.680,-2.189) -- (2.757,-2.251) -- (2.834,-2.312) -- (2.911,-2.373) -- (2.988,-2.435) -- (3.065,-2.496) -- (3.142,-2.557) -- (3.218,-2.619) -- (3.295,-2.680) -- (3.372,-2.741);
\draw[newgreen!80!black,line width=1.1pt] (0.000,0.506) -- (0.397,0.496) -- (0.582,0.533) -- (0.737,0.578) -- (0.878,0.626) -- (1.011,0.676) -- (1.138,0.727) -- (1.262,0.779) -- (1.383,0.832) -- (1.502,0.885) -- (1.620,0.938) -- (1.736,0.992) -- (1.851,1.046) -- (1.965,1.100) -- (2.079,1.155) -- (2.192,1.209) -- (2.305,1.264) -- (2.417,1.318) -- (2.529,1.373) -- (2.640,1.428) -- (2.751,1.483) -- (2.862,1.538) -- (2.973,1.593) -- (3.083,1.648) -- (3.193,1.703) -- (3.303,1.758) -- (3.413,1.813) -- (3.523,1.868) -- (3.633,1.923) -- (3.742,1.979) -- (3.852,2.034) -- (3.961,2.089) -- (4.070,2.144) -- (4.179,2.200) -- (4.288,2.255) -- (4.398,2.311) -- (4.507,2.366) -- (4.615,2.421) -- (4.724,2.477) -- (4.833,2.532) -- (4.942,2.587);
\draw[newgreen!65!black,line width=1.1pt] (-0.300,-0.150) -- (-0.305,-0.060) -- (-0.320,0.026) -- (-0.343,0.108) -- (-0.372,0.186) -- (-0.407,0.261) -- (-0.446,0.335) -- (-0.489,0.407) -- (-0.533,0.477) -- (-0.580,0.547) -- (-0.627,0.616) -- (-0.676,0.685) -- (-0.726,0.753) -- (-0.777,0.821) -- (-0.828,0.888) -- (-0.879,0.955) -- (-0.931,1.022) -- (-0.984,1.089) -- (-1.036,1.156) -- (-1.089,1.222) -- (-1.142,1.289) -- (-1.196,1.355) -- (-1.249,1.421) -- (-1.303,1.488) -- (-1.356,1.554) -- (-1.410,1.620) -- (-1.464,1.686) -- (-1.518,1.752) -- (-1.572,1.818) -- (-1.626,1.884) -- (-1.680,1.950) -- (-1.735,2.016) -- (-1.789,2.082) -- (-1.843,2.147) -- (-1.898,2.213) -- (-1.952,2.279) -- (-2.007,2.345) -- (-2.061,2.410) -- (-2.116,2.476) -- (-2.170,2.542) -- (-2.225,2.608);

\draw[black!55,dashed,line width=0.55pt] (-0.120,-0.410) -- (-0.120,0.210);
\fill[black!55] (-0.120,-0.410) circle (1.1pt);
\draw[black!55,dashed,line width=0.55pt] (0.660,-0.290) -- (0.660,0.870);
\draw[black!55,dashed,line width=0.55pt] (0.240,-0.930) -- (0.240,2.170);
\fill[black!55] (0.240,-0.930) circle (1.1pt);
\draw[black!55,dashed,line width=0.55pt] (5.220,-2.290) -- (5.220,0.190);
\fill[black!55] (5.220,-2.290) circle (1.1pt);

\foreach \x/\y in {-0.300/-0.150,0.660/-0.370,1.020/-0.890,2.700/-2.150,0.480/0.510,2.400/1.310,-1.500/1.730}{
  \fill[newgreen,draw=black,line width=0.45pt] (\x,\y) circle (2.3pt);
}

\node[rectangle,fill=black,draw=white,inner sep=0pt,minimum size=5.2pt,line width=0.5pt] at (-0.120,0.210) {};
\node[rectangle,fill=black,draw=white,inner sep=0pt,minimum size=5.2pt,line width=0.5pt] at (0.660,0.870) {};
\node[rectangle,fill=black,draw=white,inner sep=0pt,minimum size=5.2pt,line width=0.5pt] at (0.240,2.170) {};
\node[rectangle,fill=black,draw=white,inner sep=0pt,minimum size=5.2pt,line width=0.5pt] at (5.220,0.190) {};

\node[tiny,text=newgreen!80!black,anchor=north,align=center] at (1.60,-2.98) {$V_1=\{x_3=0\}\;(\Q(\sqrt2))$\\[-1pt]$x_1^2-2x_2^2=+2\text{ (solid)},\;-2\text{ (dashed)}$};
\node[tiny,text=newgreen!80!black,anchor=south,align=center] at (5.30,2.92) {$V_2=\{x_2=0\}\;(\Q(\sqrt3))$\\[-1pt]$x_1^2-3x_3^2=-2$};
\node[tiny,text=newgreen!80!black,anchor=south,align=center] at (-2.15,3.30) {$V_3=\{x_1=0\}\;(\sqrt2\Q(\sqrt6))$\\[-1pt]$2x_2^2-3x_3^2=2$};

\node[tiny,anchor=west,inner sep=4.8pt] at (2.700,-2.150) {$(10,7,0)$};
\draw[black!60,line width=0.45pt] (0.96,-0.95) -- (0.76,-1.42);
\node[tiny,anchor=north,inner sep=2pt] at (0.76,-1.44) {$(4,3,0)$};
\node[tiny,anchor=north west,inner sep=4.5pt] at (2.400,1.310) {$(5,0,3)$};
\node[tiny,anchor=east,inner sep=4.8pt] at (-1.500,1.730) {$(0,5,4)$};
\node[tiny,anchor=west,inner sep=4.8pt] at (0.240,2.170) {$(3,4,5)$};
\node[tiny,anchor=west,inner sep=4.8pt] at (5.220,0.190) {$(14,5,4)$};
\node[tiny,anchor=south west,inner sep=3.5pt] at (0.620,0.980) {$(2,1,2)$};
\draw[black!65,line width=0.55pt] (-0.165,0.320) -- (-0.48,1.02);
\node[tiny,anchor=south,inner sep=2pt] at (-0.50,1.04) {$(1,2,1)$};

\draw[black!30,rounded corners=2.5pt,fill=white] (3.55,3.88) rectangle (7.85,4.78);
\node[tiny,anchor=west] at (3.70,4.52) {\tikz[baseline=-2.4pt]\fill[newgreen,draw=black,line width=0.45pt] (0,0) circle (2.3pt);\ Pell orbits on $V_1,V_2,V_3$};
\node[tiny,anchor=west] at (3.70,4.12) {\tikz[baseline=-2.4pt]\node[rectangle,fill=black,draw=white,inner sep=0pt,minimum size=5.2pt,line width=0.5pt] at (0,0.015) {};\ isolated off-plane solutions};
\end{tikzpicture}
\caption{Integer solutions in $[0,15]\times[0,9]\times[0,6]$ of $\Nm_{\Q(\sqrt2,\sqrt3)/\Q}(x_1+x_2\sqrt2+x_3\sqrt3)=4$ (Lemma~\ref{lem:fullmodule}, Example~\ref{ex:biquadratic} and Theorem~\ref{thm:normform}). The three coordinate planes $V_1=\{x_3=0\}$ ($\Q(\sqrt2)$), $V_2=\{x_2=0\}$ ($\Q(\sqrt3)$) and $V_3=\{x_1=0\}$ ($\sqrt2\,\Q(\sqrt6)$) are the unique degenerate subspaces $\mu M'\subset\Q+\Q\sqrt2+\Q\sqrt3$; each carries exponentially spaced Pell-unit hyperbola orbits (bold green curves and dots, with solid and dashed curves on $V_1$ separating the $+2$ and $-2$ branches), which straighten into uniformly spaced lines under the logarithmic map of Figure~\ref{fig:beforeafter}. All solutions with $x_1x_2x_3\ne 0$, such as $(1,2,1)$, $(2,1,2)$, $(3,4,5)$ and $(14,5,4)$ (black squares with vertical drop-lines to $V_1$, with $(2,1,2)$ projecting directly onto the Pell point $(2,1,0)$), are provably isolated and bounded by Theorem~\ref{thm:normform}(2).}
\label{fig:affine-normform}
\end{figure}

\begin{example}\label{ex:biquadratic}
Let $K=\Q$, $S=\emptyset$, $L=\Q(\sqrt2,\sqrt3)$, $\cM=\Q+\Q\sqrt2+\Q\sqrt3$, and
\[
  F(x_1,x_2,x_3)=\Nm_{L/\Q}(x_1+x_2\sqrt2+x_3\sqrt3)=(x_1^2+2x_2^2-3x_3^2)^2-8x_1^2x_2^2=4.
\]
The only proper quadratic subfields of $L$ are $\Q(\sqrt2)$, $\Q(\sqrt3)$ and $\Q(\sqrt6)$. If $\mu M'\subseteq\cM$ for one of them, writing $\mu=a+b\sqrt2+c\sqrt3+d\sqrt6$ and requiring both $\mu$ and $\mu\sqrt{D}$ to have zero $\sqrt6$-coordinate forces $d=0$ and $c=0$ (for $D=2$), $b=0$ (for $D=3$), or $a=0$ (for $D=6$). Thus the unique degenerate terminal subspaces (Lemma~\ref{lem:fullmodule}) are the three coordinate planes $V_1=\{x_3=0\}=\Q(\sqrt2)$, $V_2=\{x_2=0\}=\Q(\sqrt3)$ and $V_3=\{x_1=0\}=\sqrt2\,\Q(\sqrt6)$, already shown at depth $1$ in Figure~\ref{fig:descent-tree}:
\begin{itemize}
  \item On $V_1$, $F=(x_1^2-2x_2^2)^2=4\iff x_1^2-2x_2^2=\pm2$. Since $\Nm_{L/\Q}(1+\sqrt2)=(-1)^2=1$, the unit $1+\sqrt2$ itself lies in $\cU^{(1)}_1$ (generating both $(0,1,0)$ and $(2,1,0)$ in one orbit, while the norm-$+1$ subgroup $\pm\langle3+2\sqrt2\rangle$ of $\Q(\sqrt2)$ has index $2$, illustrating Theorem~\ref{thm:normform}(2)).
  \item On $V_2$, $x_1^2-3x_3^2=-2$ ($+2$ fails mod $3$), with base point $(1,0,1)$ and generator $2+\sqrt3$.
  \item On $V_3$, $2x_2^2-3x_3^2=2$ ($-2$ fails mod $3$), with base point $(0,1,0)$ and generator $5+2\sqrt6$ (note that $(0,1,0)$ lies in both $V_1$ and $V_3$).
\end{itemize}
Every solution with $x_1x_2x_3\ne0$ lies outside $V_1\cup V_2\cup V_3$, hence on a $1$-dimensional terminal leaf of Figure~\ref{fig:descent-tree}, and is provably isolated and bounded by Theorem~\ref{thm:normform}(2) (Figure~\ref{fig:affine-normform}): for example, $(1,2,1)$, $(2,1,2)$, $(3,4,5)$ and $(14,5,4)$ all satisfy $F(\bx)=4$.
\end{example}

\section{The decision algorithm}\label{sec:algorithm}

Two preliminary steps remove the assumptions of Sections~\ref{sec:descent}--\ref{sec:terminal}: the form is given by its coefficients, and it need not have full rank.

\begin{lemma}\label{lem:splitting}
Let $F=\sum_{|\mathbf a|=n}f_{\mathbf a}\mathbf X^{\mathbf a}\in K[X_1,\dots,X_m]$ be a nonzero decomposable form of degree $n\ge1$, and let $h(1,F)$ be the affine height of its coefficient vector. One can compute a finite Galois extension $E/K$ with $[E:K]\le n!$, an algebraic integer $\theta\in\cO_E$ with $E=\Q(\theta)$ (so $\theta$ also generates $E$ over $K$ as needed in Lemma~\ref{lem:etale}), and a factorization \eqref{eq:F}, with explicit bounds for $\log|D_E|$, $h(\theta)$, $h(c)$ and $H(L)$ in terms of $d_K$, $m$, $n$, $h(1,F)$ and the height $h(\theta_K)$ of the generator $\theta_K\in\cO_K$ of $K$ by which $K$ is given.
\end{lemma}

The proof, an explicit shear, primitive-element and Vandermonde-discriminant estimate, is given in Appendix~\ref{app:splitting}.

\begin{lemma}\label{lem:rank}
Let $F$ have rank $r_F<m$, that is, $W_0=\bigcap_i\ker L_i\subseteq E^m$ has dimension $m-r_F>0$. Then $W_0$ is defined over $K$, and one can compute a complement $W_1$ spanned by $r_F$ coordinate vectors, an integer $D_0\ge1$ clearing the denominators of the projection $\pi\colon K^m\to W_1$ along $W_0$, and a pseudo-basis of the $\OKS$-module $W_0\cap\OKS^m$ (a decomposition $\bigoplus_i\mathfrak a_i\mathbf v_i$ with nonzero fractional ideals $\mathfrak a_i$ of $\OKS$). For $\bx\in\OKS^m$, $F(\bx)=D_0^{-n}F|_{W_1}(D_0\pi(\bx))$, where $F|_{W_1}$ is a full-rank decomposable form in $r_F$ variables, and the solutions of $F(\bx)=b$ (respectively $F(\bx)\in b\,\OKS^\times$) are exactly the cosets $\bx_0+(W_0\cap\OKS^m)$ over the solutions $D_0\pi(\bx_0)$ of $F|_{W_1}(\bz)=D_0^nb$ (respectively $F|_{W_1}(\bz)\in D_0^nb\,\OKS^\times$) that lie in the lattice $\Lambda_0=D_0\pi(\OKS^m)$.
\end{lemma}

\begin{proof}
$W_0$ is $G$-stable because $F$ has coefficients in $K$, so it is defined over $K$. Since $F$ depends only on $\pi(\bx)$ and is homogeneous of degree $n$, $F(\bx)=D_0^{-n}F(D_0\pi(\bx))$. The rest is linear algebra over the Dedekind domain $\OKS$ (Hermite normal form over Dedekind domains~\cite[Chapter~1]{Cohen2000}).
\end{proof}

\goodbreak
\begin{proof}[Proof of Theorem~\ref{thm:algorithm}]
Given $(K,S,F,b)$:
\begin{enumerate}
\item compute $E$, $\theta$ and the factorization \eqref{eq:F} (Lemma~\ref{lem:splitting});
\item if $F$ has rank $r_F<m$, pass to $F|_{W_1}$ with right-hand side $D_0^nb$ and record the lattice $\Lambda_0=D_0\pi(\OKS^m)$ and a pseudo-basis of the kernel module $W_0\cap\OKS^m$ (Lemma~\ref{lem:rank});
\item compute $T'$ (Lemma~\ref{lem:Tprime}) and the terminal subspaces $V_1,\dots,V_\kappa$ (Lemma~\ref{lem:tree});
\item for each $V_\ell$ compute $\Phi_{V_\ell}$ and $D_{V_\ell}$ (Lemma~\ref{lem:etale}), the groups $\cU_{V_\ell}$ and $\cU^{(1)}_{V_\ell}$ with their torsion and free generators, and the finitely many representatives $\by^{(\ell,\nu)}$ of solutions of \eqref{eq:U} (Lemma~\ref{lem:units});
\item for \eqref{eq:E}, keep the orbits with $w_\nu^{-1}\in\psi_{V_\ell}(\cU_{V_\ell})$ and replace them by the cosets $\tilde\by^{(\ell,\nu)}\cU^{(1)}_{V_\ell}$ (Lemma~\ref{lem:units}(3)); for \eqref{eq:U}, keep all orbits $\by^{(\ell,\nu)}\cU_{V_\ell}$;
\item if $r_F<m$, write $\mathbf c\,\mathcal G_\ell$ for each surviving coset ($\tilde\by^{(\ell,\nu)}\cU^{(1)}_{V_\ell}$ for \eqref{eq:E}, $\by^{(\ell,\nu)}\cU_{V_\ell}$ for \eqref{eq:U}), split it modulo the finite-index subgroup $\mathcal G_\ell^{\mathrm{cong}}=\{\bu\in\mathcal G_\ell:u_j\equiv1\bmod D_0D_{V_\ell}^2\text{ for all }j\}$ into sub-cosets $\mathbf c_t\,\mathcal G_\ell^{\mathrm{cong}}$, discard those with $\bz_t:=\Phi_{V_\ell}^{-1}(\mathbf c_t)\notin\Lambda_0$, lift each surviving $\bz_t$ to a base point $\bx_t\in\OKS^m$ with $D_0\pi(\bx_t)=\bz_t$, and output the family $\bx_t+D_0^{-1}\bigl(\Phi_{V_\ell}^{-1}(\mathbf c_t\,\mathcal G_\ell^{\mathrm{cong}})-\bz_t\bigr)+(W_0\cap\OKS^m)\subseteq\OKS^m$.
\end{enumerate}

Step~6 is legitimate because membership in $\Lambda_0=D_0\pi(\OKS^m)$ depends only on $\bu\bmod D_0D_{V_\ell}^2$. Indeed, $\pi$ is the identity on $W_1$, so $D_0\OKS^{r_F}\subseteq\Lambda_0\subseteq\OKS^{r_F}$ in the coordinates of $W_1$. If $\bu\in\mathcal G_\ell^{\mathrm{cong}}$, then for $\mathbf c_t\in\Lambda_{V_\ell}\subseteq D_{V_\ell}^{-1}\prod_j\cO_{K_j,S_j}$ we have $\mathbf c_t(\bu-\mathbf1)\in D_0D_{V_\ell}\prod_j\cO_{K_j,S_j}\subseteq D_0\Lambda_{V_\ell}$ by \eqref{eq:lattice}, so $\Phi_{V_\ell}^{-1}(\mathbf c_t\bu)-\bz_t\in D_0\OKS^{r_F}\subseteq\Lambda_0$. Hence each sub-coset lies entirely inside or entirely outside $\Lambda_0$. Generators of $\mathcal G_\ell^{\mathrm{cong}}$ (its torsion subgroup and a $\Z$-basis of a free complement) are computed from those of $\mathcal G_\ell$ by Hermite normal form on the exponent lattice, exactly as in the proof of Lemma~\ref{lem:units}(1). Moreover, for each surviving $\bz_t\in\Lambda_0$ a lift $\bx_t\in\OKS^m$ with $D_0\pi(\bx_t)=\bz_t$ is computable by Hermite normal form over $\OKS$~\cite[Chapter~1]{Cohen2000}; for every $\bu\in\mathcal G_\ell^{\mathrm{cong}}$ the vector $\bx(\bu):=\bx_t+D_0^{-1}\bigl(\Phi_{V_\ell}^{-1}(\mathbf c_t\bu)-\bz_t\bigr)$ lies in $\OKS^m$ (identifying $W_1\cap\OKS^m=\OKS^{r_F}\subseteq\OKS^m$) and satisfies $D_0\pi(\bx(\bu))=\bz_t+(\Phi_{V_\ell}^{-1}(\mathbf c_t\bu)-\bz_t)=\Phi_{V_\ell}^{-1}(\mathbf c_t\bu)$, so adding $W_0\cap\OKS^m$ yields the exact set of lifts in $\OKS^m$.

\emph{Termination and decision criteria.} Every step terminates. A solution exists if and only if some coset survives. There are infinitely many solutions of \eqref{eq:E} if and only if some coset survives and either $r_F<m$ or the coset comes from a subspace with $\rho_S(V_\ell)>0$. The same criterion decides whether \eqref{eq:U} has infinitely many classes modulo $\OKS^\times$: when $r_F<m$, distinct translations $\bx_0+\mathbf w_1,\bx_0+\mathbf w_2$ ($\mathbf w_i\in W_0\cap\OKS^m$) lie in distinct $\OKS^\times$-classes, because $\bx_0+\mathbf w_1=\varepsilon(\bx_0+\mathbf w_2)$ implies $\pi(\bx_0)=\varepsilon\pi(\bx_0)$ and hence $\varepsilon=1$ (as $F(\pi(\bx_0))\ne0$), so no solution or $\OKS^\times$-class is isolated.

\emph{Removing duplicates and formatting the output.} When $r_F=m$, every infinite family on any terminal subspace $V$ is contained in the union of the infinite leaf families: indeed, if $Z^\circ$ is the identity component of the Zariski closure of $\cU_V^{(1)}$ in the algebraic torus $\operatorname{Res}_{A_V/K}(\mathbb G_m)$ over $\overline{\Q}$ and $\mathcal H=\cU_V^{(1)}\cap Z^\circ(K)$ (finite index in $\cU_V^{(1)}$), then each coset $\Phi_V^{-1}(\mathbf c\,\mathcal H)$ has irreducible Zariski closure covered by the leaves $V_1,\dots,V_\kappa$, so it lies entirely in a single leaf $V_\ell$ with $\rho_S(V_\ell)>0$ and hence in the union of the infinite leaf families on $V_\ell$ (the same argument with $\cU_V$ and $\OKS^\times$-classes applies to \eqref{eq:U}). Thus a solution $\bx$ of \eqref{eq:E} found on a leaf with $\rho_S=0$ is isolated if and only if it lies in no leaf family $\Phi_{V_\ell}^{-1}(\tilde\by\,\cU^{(1)}_{V_\ell})$ with $\rho:=\rho_S(V_\ell)>0$. To decide membership in such a family exactly, test $\bx\in V_\ell$ and $\mathbf v:=\Phi_{V_\ell}(\bx)\tilde\by^{-1}\in\prod_j\cO_{K_j,S_j}^\times$. Let $\mathbf h_1,\dots,\mathbf h_\rho$ be our computed $\Z$-basis of a free complement in $\cU^{(1)}_{V_\ell}$, and write $\Log_{V_\ell}=(\Log_j)_{j=1}^s$ for the combined logarithmic vector. The vectors $\Log_{V_\ell}(\mathbf h_i)$ are $\R$-linearly independent; picking $\rho$ coordinates giving an invertible $\rho\times\rho$ matrix $M$ (certified nonzero by interval arithmetic at increasing precision), we approximate the real solution $\mathbf c$ of $M\mathbf c=\Log_{V_\ell}(\mathbf v)|_{\text{rows}}$ to certified accuracy $<1/4$ in every coordinate (possible since $\mathbf v$ and $\mathbf h_i$ are explicit algebraic numbers), round to the nearest integers $n_i=[c_i]$, and test exact algebraic membership of $\mathbf v\prod_{i=1}^\rho\mathbf h_i^{-n_i}$ in the finite torsion subgroup $\cU^{(1),\mathrm{tors}}_{V_\ell}$. For \eqref{eq:U} with $r_F=m$, each coset with $\rho_S(V_\ell)=0$ splits into finitely many explicit $\OKS^\times$-classes (by listing coset representatives of the finite quotient $\cU_{V_\ell}/\OKS^\times$ from their computed bases), and membership of a class $\OKS^\times\bx$ in an infinite family $\Phi_{V_{\ell'}}^{-1}(\by'\cU_{V_{\ell'}})$ is decided by the same exact rounding-and-torsion test on $\cU_{V_{\ell'}}$ (since $\OKS^\times\subseteq\cU_{V_{\ell'}}$). Removing duplicates leaves the isolated solutions (or isolated $\OKS^\times$-classes) and, for each infinite family, a base point and generators.
\end{proof}

\begin{remark}\label{rem:EGalgorithm}
Evertse and Gy\H{o}ry~\cite[\S3]{EvertseGyory1988} gave an algorithm deciding their uniform finiteness criterion, while noting in 1997 that fixed-ring finiteness of $\OKS^\times$-classes for \eqref{eq:U} was ``as yet not effectively decidable''~\cite[p.~375]{EvertseGyory1997}. Theorem~\ref{thm:algorithm} resolves both \eqref{eq:E} and \eqref{eq:U} for every decomposable form and fixed $S$, extending the previously known algorithms for full norm forms~\cite{FinckePohst1983,Simon2002} and special classes (Section~\ref{sec:intro}).
\end{remark}

\section{Discussion}\label{sec:discussion}

\emph{Dependence on Theorem~\ref{thm:alpoge}.} Every result above uses Theorem~\ref{thm:alpoge} and nothing else beyond classical number theory (including the estimates for units in Appendix~\ref{app:units}). Our arguments use two features of it: the threshold is linear in $1+H(L)+\log|D_K|+Q_T$, and the bound for $h(\by)$ does not depend on $t$, $T$, $d$ or $D_K$. Any statement with these two features, with another constant in place of $C_{\mathrm{sub}}$, gives the same results with correspondingly changed bounds.

\emph{Size of the bounds.} The constants are elementary but very large: $C_{\mathrm{sub}}$ is doubly exponential in the dimension, and the recursion of Definition~\ref{def:Ak} squares it at each step. For practical computation one would combine our bounds with reduction techniques, as is done after Baker's method. Any of the following would reduce the size of the bounds considerably.

\begin{question}\label{q:bounds}
(1) Can an effective Subspace Theorem of the form of Theorem~\ref{thm:alpoge} be proved with a constant $C_{\mathrm{sub}}$ that depends polynomially on the dimension? (2) Can the induction of Section~\ref{sec:sunit} be carried out without squaring $A_{k-1}(d)$ at each step (Definition~\ref{def:Ak})? (3) In the degenerate case ($\rho_S(V)>0$), can the height bounds for the base points and unit-group generators in Theorems~\ref{thm:normform}(2) and~\ref{thm:decomposable} also be made linear in $h(b)$ and $Q_S$, avoiding the congruence-subgroup index $D_V^{2rd_K}$?
\end{question}

\emph{Dependence on $b$ and $S$.} Already for $m=1$, the solution of $x^n=b$ has height $h(b)/n$, so a linear dependence on $h(b)$ is unavoidable. In the $(K,S)$-non-degenerate case, Theorems~\ref{thm:normform}(1) and~\ref{thm:decomposable} achieve this optimal linear dependence in both $h(b)$ and $Q_S$ (with explicit coefficients depending only on $K$ and $F$). The Baker-type bounds for Thue equations and triangularly connected decomposable forms~\cite{GyoryYu2006,Gyory2019} depend on $S$ through $\max_{v\in S}\Nm\mathfrak p_v$ and the $S$-regulator, with constants depending on $h(b)$; ours is linear in both $h(b)$ and $Q_S$ (as in Theorem~\ref{thm:sunit}). This also gives an explicit bound for each fixed value of the parameter $t$ in the pencils of norm form equations studied by Amoroso, Masser and Zannier~\cite{AMZ2021,AMZ2026}. By contrast, in the degenerate case ($\rho_S(V)>0$), the lattice denominator $D_V=\exp(O(Y_{\max}))$ enters polynomially through the congruence-subgroup index $D_V^{2rd_K}$ of Lemma~\ref{lem:units}(1) and the factors $D_V^{2d_{K_j}}$ of Lemma~\ref{lem:unitgens}, making our base-point and generator bounds exponential in $h(b)$ and $Q_S$; Question~\ref{q:bounds}(3) asks whether this factor can also be removed.

\emph{Systems of decomposable form equations.} Gy\H{o}ry's structure theorem~\cite{Gyory1993} treats systems $F_1(\bx)=b_1,\dots,F_t(\bx)=b_t$ of decomposable form equations simultaneously. We expect the method of Sections~\ref{sec:descent}--\ref{sec:algorithm} to extend to systems as well, by running the descent tree on the union of the linear factors of $F_1,\dots,F_t$ and replacing Lemma~\ref{lem:unit-system} by its simultaneous version for the norm maps of all $F_i$; we do not carry this out here.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\appendix

\section{Explicit estimates for units and unit-group linear systems}\label{app:units}

This appendix provides the unit-group bases and linear-system bounds used in Lemma~\ref{lem:units}. Let $K'$ be a number field of degree $d'$, discriminant $D_{K'}$, class number $h_{K'}$, regulator $R_{K'}$ and $w_{K'}$ roots of unity, and let $S'$ be a finite set of finite places of $K'$. Put $r_\infty=|M_{K'}^\infty|-1$ and $\rho'=r_\infty+|S'|$, the rank of the group of $S'$-units, and write $\eul=\exp(1)$.

\begin{lemma}\label{lem:unitbounds}
If $d'\ge2$ then $R_{K'}>0.205$ and
\[
  h_{K'}R_{K'}\le(2\eul\log|D_{K'}|)^{d'}|D_{K'}|^{1/2},\qquad h_{K'}\le5(2\eul\log|D_{K'}|)^{d'}|D_{K'}|^{1/2}.
\]
If $u\in\cO_{K'}^\times$ is not a root of unity, then $h(u)>\frac1{65d'^3}$.
\end{lemma}

\begin{proof}
Louboutin~\cite[Theorem~1]{Louboutin2000} bounds the residue $\kappa_{K'}$ at $s=1$ of the Dedekind zeta function of $K'$: $\kappa_{K'}\le\bigl(\frac{\eul\log|D_{K'}|}{2(d'-1)}\bigr)^{d'-1}$. By the analytic class number formula,
\[
  h_{K'}R_{K'}=\frac{\kappa_{K'}w_{K'}|D_{K'}|^{1/2}}{2^{r_1}(2\pi)^{r_2}}\le\frac{w_{K'}}2\,\kappa_{K'}|D_{K'}|^{1/2},
\]
where $r_1,r_2$ are the numbers of real and complex places and $2^{r_1}(2\pi)^{r_2}\ge2$ because $d'\ge2$. With $w_{K'}\le2d'^2$ (from $\varphi(w_{K'})\le d'$) this gives the first bound. Friedman~\cite[Theorem~B]{Friedman1989} showed that the smallest regulator of a number field is $0.2052$ to four places, so $R_{K'}>0.205$, and the bound for $h_{K'}$ follows. Blanksby and Montgomery~\cite{BlanksbyMontgomery1971} proved that a non-torsion algebraic integer of degree $\delta$ has Mahler measure greater than $1+\frac1{52\delta\log(6\delta)}$. With $\delta\le d'$ and $x=(52d'\log(6d'))^{-1}<1/258$, $h(u)\ge\frac1{d'}\log(1+x)>\frac{0.997x}{d'}\ge\frac1{65d'^3}$, because $\max_{d\ge2}\frac{52\log(6d)}{0.997d}=\frac{26\log12}{0.997}<64.82$.
\end{proof}

\begin{lemma}\label{lem:unitgens}
Let $D\ge1$ be an integer. There are multiplicatively independent $S'$-units $g_1,\dots,g_{\rho'}$ of $K'$, all $\equiv1\bmod D^2\cO_{K',S'}$, generating a subgroup of finite index, with
\[
  h(g_\alpha)\le B_{\mathrm{gen}}(K',S',D):=D^{2d'}\max\Bigl(C_1R_{K'},\ \max_{w\in S'}\bigl(\tfrac{h_{K'}}{d'}\log\Nm\mathfrak p_w+r_\infty d'C_1R_{K'}\bigr)\Bigr),
\]
where $C_1=C_1(d')=(65d'^4)^{r_\infty}$ and the inner maximum is omitted when $S'=\emptyset$.
Moreover, $\cO_{K',S'}^\times/\mu_{K'}$ has a computable $\Z$-basis of elements of height at most $\rho'B_{\mathrm{gen}}(K',S',1)$ (and $\mu_{K'}$ is computable), and the $S'$-regulator of $K'$ is at least $0.205(\log2)^{|S'|}$. Whenever $r_\infty=0$ (that is, $K'=\Q$ or imaginary quadratic), all of this holds with the standard convention $R_{K'}=1$ (and $h_\Q=1$).
\end{lemma}

\begin{proof}
If $r_\infty\ge1$, let $\iota(u)=(\varepsilon_v\log|u|_v)_{v\in M_{K'}^\infty}$; it maps $\cO_{K'}^\times$ onto a lattice in the trace-zero hyperplane of covolume $\sqrt{r_\infty+1}\,R_{K'}$, and $\|\iota(u)\|_1=2d'h(u)$. By Lemma~\ref{lem:unitbounds} the first successive minimum is at least $\frac2{65d'^2\sqrt{r_\infty+1}}$. Minkowski's second theorem, with the volume of the unit ball at least $d'^{-r_\infty}$ (the Euclidean unit ball of the $r_\infty$-dimensional hyperplane contains a cube of side $2/\sqrt{r_\infty}$, of volume $(2/\sqrt{r_\infty})^{r_\infty}\ge r_\infty^{-r_\infty}\ge d'^{-r_\infty}$), gives independent units $u_1,\dots,u_{r_\infty}$ with $h(u_a)\le65^{r_\infty-1}(r_\infty+1)^{(r_\infty+1)/2}d'^{3r_\infty-3}R_{K'}\le C_1(d')R_{K'}$. For $w\in S'$, the ideal $\mathfrak p_w^{h_{K'}}$ is principal; balancing a generator $\pi_w$ by powers of the $u_a$ gives $h(\pi_w)\le\frac{h_{K'}}{d'}\log\Nm\mathfrak p_w+r_\infty d'C_1(d')R_{K'}$. The group $(\cO_{K',S'}/D^2)^\times$ has order $o\le D^{2d'}$, so the $o$-th powers of the $u_a$ and $\pi_w$ are $\equiv1\bmod D^2$; this gives the $g_\alpha$. A lattice containing a full-rank sublattice with basis $g_1,\dots,g_{\rho'}$ has a basis $g'_i=\sum_{a\le i}q_{ia}g_a$ with $|q_{ia}|\le1$ (in logarithmic coordinates), which gives a $\Z$-basis of $\cO_{K',S'}^\times/\mu_{K'}$ of height at most $B_0:=\rho'B_{\mathrm{gen}}(K',S',1)$. The $S'$-regulator equals $R_{K'}$ times a positive integer (an index) times $\prod_{w\in S'}\log\Nm\mathfrak p_w$~\cite[\S1.8]{EvertseGyoryBook2015}, and each $\log\Nm\mathfrak p_w\ge\log2$.

To compute $\mu_{K'}$ and this bounded-height $\Z$-basis explicitly (alternatively, see~\cite[Chapter~7]{Cohen2000}), bound $R_{K'}\le h_{K'}R_{K'}$ and $h_{K'}$ via Lemma~\ref{lem:unitbounds} (when $d'\ge2$; for $K'=\Q$, $R_\Q=h_\Q=1$) to obtain an explicit upper bound $\overline B_0\ge B_0$, and list the finite set $W$ of all $S'$-units of $K'$ of height at most $\overline B_0$ by Northcott enumeration as in the proof of Theorem~\ref{thm:sunit}. The elements of $W$ of height $0$ (equivalently, satisfying $x^k=1$ for some $1\le k\le 2d'^2$) form $\mu_{K'}$. Since $W$ contains a $\Z$-basis of $\cO_{K',S'}^\times/\mu_{K'}$, it generates $\cO_{K',S'}^\times$. A $\rho'$-tuple $(\eta_1,\dots,\eta_{\rho'})\in W^{\rho'}$ is a $\Z$-basis modulo $\mu_{K'}$ if and only if the $(\rho'\times\rho')$ minor $\Delta$ of $(\Log(\eta_i))$ obtained by deleting one row satisfies $|\Delta|\ge 0.205(\log2)^{|S'|}$ (forcing independence; since dependent tuples have $\Delta=0$ while independent tuples satisfy $|\Delta|\ge R_{K',S'}\ge 0.2052(\log2)^{|S'|}$, interval arithmetic to accuracy $<0.1(\log2)^{|S'|}$ decides this in finite time) and every $\gamma\in W$ lies in $\mu_{K'}\langle\eta_1,\dots,\eta_{\rho'}\rangle$, which is verified exactly by approximating the real coordinates of $\Log(\gamma)$ in the basis $\Log(\eta_i)$ to precision $<1/4$, rounding to integers $n_i$, and checking $\gamma\prod\eta_i^{-n_i}\in\mu_{K'}$.
\end{proof}

\begin{lemma}\label{lem:unit-system}
Keep the notation of Lemma~\ref{lem:units} for a terminal subspace $V$, with $\cU_V=\cU_V^{\mathrm{tors}}\times\bigoplus_{a=1}^{\rho_{\mathrm{tot}}}\Z\boldsymbol{\beta}_a$, $\max_jh(\beta_{a,j})\le H_{\cU}$, and generators $\boldsymbol{\eta}_1,\dots,\boldsymbol{\eta}_{s'}$ ($s'\le s\le r$) of $\cU_V^{\mathrm{tors}}$. Put $\rho_K=|M_K^\infty|+|S|-1$, $B_K=\rho_KB_{\mathrm{gen}}(K,S,1)$, $H_{w_\nu}=h(b)+h(c'_V)+nB_{\mathrm{fund}}(V)$, $q_\psi=\rho_{\mathrm{tot}}+s'+1$, and
\[
  \Theta=\frac{2d_K\max(nH_{\cU},H_{w_\nu})\,(2d_KB_K)^{\rho_K-1}}{0.205(\log2)^{|S|}}+|\mu_K|\qquad(\text{or }\Theta=|\mu_K|\text{ if }\rho_K=0),
\]
together with $\Xi=(\sqrt{\rho_K+1}\,\Theta)^{\rho_K+1}$. Let $A_\psi\in M_{(\rho_K+1)\times q_\psi}(\Z)$ be the integer matrix recording the coordinates in $\Z/|\mu_K|\Z\times\Z^{\rho_K}$ of $\psi_V(\boldsymbol{\beta}_1),\dots,\psi_V(\boldsymbol{\beta}_{\rho_{\mathrm{tot}}})$, $\psi_V(\boldsymbol{\eta}_1),\dots,\psi_V(\boldsymbol{\eta}_{s'})$ (with row~$0$ in $\{0,\dots,|\mu_K|-1\}$), followed by the column $|\mu_K|\mathbf e_0$, and let $\mathbf t\in\Z^{\rho_K+1}$ be the coordinate vector of $w_\nu^{-1}$. Then:
\begin{enumerate}
  \item $p':=\rank A_\psi=\rho_K+1$, and deciding whether $w_\nu^{-1}\in\psi_V(\cU_V)$ (equivalently, whether $A_\psi\mathbf k=\mathbf t$ has a solution $\mathbf k\in\Z^{q_\psi}$) is decidable by the Smith normal form of $A_\psi$.
  \item Whenever $A_\psi\mathbf k=\mathbf t$ is solvable in $\Z^{q_\psi}$, it has a computable integer solution $\mathbf k'$ with $\max_i|k'_i|\le(q_\psi+1)\Xi$, yielding $\bu^{(\nu)}\in\cU_V$ with $\psi_V(\bu^{(\nu)})=w_\nu^{-1}$ and $\max_jh(u^{(\nu)}_j)\le q_\psi(q_\psi+1)\Xi H_{\cU}$.
  \item One can compute $\cU_V^{(1),\mathrm{tors}}=\cU_V^{(1)}\cap\cU_V^{\mathrm{tors}}$ together with a $\Z$-basis $\mathbf h_1,\dots,\mathbf h_{\rho_S(V)}\in\cU_V^{(1)}$ of a free complement ($\cU_V^{(1)}=\cU_V^{(1),\mathrm{tors}}\times\bigoplus_i\Z\mathbf h_i$) satisfying $\max_jh(h_{i,j})\le q_\psi^2\Xi H_{\cU}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Every $\bu\in\cU_V$ has the form $\prod_{a=1}^{\rho_{\mathrm{tot}}}\boldsymbol{\beta}_a^{k_a}\prod_{b=1}^{s'}\boldsymbol{\eta}_b^{k_{\rho_{\mathrm{tot}}+b}}$, so $\psi_V(\bu)=w_\nu^{-1}$ if and only if $A_\psi\mathbf k=\mathbf t$ for some $\mathbf k\in\Z^{q_\psi}$. Because $\psi_V(\cU_V)$ has finite index in $\OKS^\times$ (Lemma~\ref{lem:units}(1)) and $\psi_V(\boldsymbol{\eta}_b)\in\mu_K$ vanishes in the bottom $\rho_K$ rows, the bottom $\rho_K$ rows have rank $\rho_K$ on the first $\rho_{\mathrm{tot}}$ columns; together with the last column $|\mu_K|\mathbf e_0$, this gives $p'=\rank A_\psi=\rho_K+1$. Smith normal form decides solvability of $A_\psi\mathbf k=\mathbf t$ over $\Z$ and computes a $\Z$-basis of $\ker A_\psi\cap\Z^{q_\psi}$.

(2) To bound the entries of $(A_\psi\,|\,\mathbf t)$, observe that for $\rho_K=0$ every entry lies in $[0,|\mu_K|]$, so $\Theta=|\mu_K|$. For $\rho_K\ge1$, Cramer's rule applied to the logarithmic map $\Log(a)=(\varepsilon_v\log|a|_v)_{v\in M_K^\infty\cup S}$ expresses the free coordinates of an $S$-unit $a\in\OKS^\times$ as quotients of $\rho_K\times\rho_K$ determinants: the numerator is at most $2d_Kh(a)(2d_KB_K)^{\rho_K-1}$ by Hadamard's inequality (since $\|\Log(a)\|_1\le2d_Kh(a)$ and the basis of $\OKS^\times/\mu_K$ has height at most $B_K$), and the denominator is, up to sign, the $S$-regulator of $K$, which is at least $0.205(\log2)^{|S|}$ by Lemma~\ref{lem:unitgens}. Since $h(\psi_V(\boldsymbol{\beta}_a))\le nH_{\cU}$ and $h(w_\nu)\le H_{w_\nu}$ by \eqref{eq:normproduct}, every entry of $(A_\psi\,|\,\mathbf t)$ has absolute value at most $\Theta$. By Hadamard's inequality, every minor of $(A_\psi\,|\,\mathbf t)$ is at most $\Xi$.

Choose $\rho_K$ linearly independent columns among the first $\rho_{\mathrm{tot}}$ columns (spanning the bottom $\rho_K$ rows) together with the last column $|\mu_K|\mathbf e_0$; these $p'=\rho_K+1$ pivot columns form an invertible $p'\times p'$ submatrix of $A_\psi$. Cramer's rule gives a rational solution $\mathbf k_0$ of $A_\psi\mathbf k_0=\mathbf t$, supported on the pivot columns, with $|k_{0,i}|\le\Xi$, together with $q_\psi-p'$ linearly independent integer vectors $\mathbf w^{(1)},\dots,\mathbf w^{(q_\psi-p')}\in\ker A_\psi\cap\Z^{q_\psi}$ (one for each non-pivot column) whose entries are $p'\times p'$ minors of $A_\psi$, hence bounded in absolute value by $\Xi$. Reducing any integer solution $\mathbf k$ (from Smith normal form) modulo the lattice spanned by the $\mathbf w^{(l)}$ gives an integer solution $\mathbf k'$ within $\frac{q_\psi-p'}2\Xi$ of $\mathbf k_0$ in every coordinate, so $|k'_i|\le(q_\psi+1)\Xi$. Since the torsion generators $\boldsymbol{\eta}_b$ have height $0$, the resulting $\bu^{(\nu)}=\prod_{a=1}^{\rho_{\mathrm{tot}}}\boldsymbol{\beta}_a^{k'_a}\prod_{b=1}^{s'}\boldsymbol{\eta}_b^{k'_{\rho_{\mathrm{tot}}+b}}$ satisfies $\max_jh(u^{(\nu)}_j)\le\rho_{\mathrm{tot}}(q_\psi+1)\Xi H_{\cU}\le q_\psi(q_\psi+1)\Xi H_{\cU}$.

(3) Testing all elements of the finite group $\cU_V^{\mathrm{tors}}$ for $\psi_V(\boldsymbol{\tau})=1$ computes $\cU_V^{(1),\mathrm{tors}}$. Let $\pi_{\mathrm{free}}\colon\Z^{q_\psi}\to\Z^{\rho_{\mathrm{tot}}}$ project onto the first $\rho_{\mathrm{tot}}$ coordinates (the exponents of $\boldsymbol{\beta}_1,\dots,\boldsymbol{\beta}_{\rho_{\mathrm{tot}}}$). Because $\cU_V=\cU_V^{\mathrm{tors}}\times\bigoplus_a\Z\boldsymbol{\beta}_a$, the free quotient $\cU_V^{(1)}/\cU_V^{(1),\mathrm{tors}}$ is isomorphic to the lattice $\Lambda^{(1)}=\pi_{\mathrm{free}}(\ker A_\psi\cap\Z^{q_\psi})\subseteq\Z^{\rho_{\mathrm{tot}}}$ of rank $r':=\rho_S(V)=\rho_{\mathrm{tot}}-\rho_K$. If $r'=0$ the free complement is trivial. Otherwise, the $r'$ non-pivot columns among the first $\rho_{\mathrm{tot}}$ columns yield $r'$ vectors $\mathbf w^{(l)}\in\ker A_\psi\cap\Z^{q_\psi}$ whose projections $\bar{\mathbf w}^{(1)},\dots,\bar{\mathbf w}^{(r')}\in\Lambda^{(1)}$ are linearly independent (each is nonzero in its own non-pivot free column and zero in the other $r'-1$) with entries at most $\Xi$. From the Smith normal form basis of $\ker A_\psi\cap\Z^{q_\psi}$, Hermite normal form computes a $\Z$-basis of $\Lambda^{(1)}$; expressing it in the $\Q$-basis $\bar{\mathbf w}^{(1)},\dots,\bar{\mathbf w}^{(r')}$ and triangularizing with off-diagonal coordinates reduced into $[-\frac12,\frac12]$ (as in Lemma~\ref{lem:unitgens}) produces a computable $\Z$-basis $\bz^{(1)},\dots,\bz^{(r')}$ of $\Lambda^{(1)}$ of the form $\bz^{(i)}=\sum_{l\le i}q_{il}\bar{\mathbf w}^{(l)}$ with $|q_{il}|\le1$, hence $|z^{(i)}_a|\le r'\Xi$. For each $i$, testing the finitely many $\boldsymbol{\tau}^{(i)}\in\cU_V^{\mathrm{tors}}$ yields a lift $\mathbf h_i=\boldsymbol{\tau}^{(i)}\prod_{a=1}^{\rho_{\mathrm{tot}}}\boldsymbol{\beta}_a^{z^{(i)}_a}\in\cU_V^{(1)}$ (guaranteed to exist by definition of $\Lambda^{(1)}$). Since $\boldsymbol{\tau}^{(i)}$ has height $0$, $\max_jh(h_{i,j})\le\rho_{\mathrm{tot}}r'\Xi H_{\cU}\le q_\psi^2\Xi H_{\cU}$, and $\cU_V^{(1)}=\cU_V^{(1),\mathrm{tors}}\times\bigoplus_{i=1}^{r'}\Z\mathbf h_i$.
\end{proof}

\section{Effective splitting fields}\label{app:splitting}

We give the proof of Lemma~\ref{lem:splitting}.

\begin{proof}[Proof of Lemma~\ref{lem:splitting}]
If $m=1$, then $F=cX_1^n$ with $c\in K^\times$, so we take $E=K$, $\theta=\theta_K$, $L_1=\dots=L_n=X_1$ ($H(L)=0$, $h(c)=h(1,F)$), and the Vandermonde bound below gives $\log|D_K|\le d_K\log d_K+2d_K(d_K-1)h(\theta_K)$. Let $m\ge2$.

\emph{Shear and root heights.} Since $F\ne0$ has degree at most $n$ in each variable, there is $\mathbf p\in\{0,\dots,n\}^m$ with $F(\mathbf p)\ne0$; after permuting the variables we may assume $p_1\ne0$. Let $\Gamma$ be the identity matrix with its first column replaced by $\mathbf p$; then $\det\Gamma=p_1\ne0$ and the entries of $\Gamma$ are at most $n$. Then $\widetilde F(\mathbf Y)=F(\Gamma\mathbf Y)$ has $\widetilde F(1,0,\dots,0)=c:=F(\mathbf p)\ne0$, and expanding each monomial gives $h(1,\widetilde F)\le h(1,F)+c_1(m,n)=:H_{\widetilde F}$ with $c_1(m,n)=n\log(n+1)+\log\binom{n+m-1}{m-1}$: the coordinates of $\Gamma\mathbf Y$ are $p_1Y_1$ and $Y_i+p_iY_1$, so each monomial of degree $n$ expands into coefficients of total absolute value at most $(n+1)^n$, and $F$ has at most $\binom{n+m-1}{m-1}$ monomials. Hence $\widetilde F=c\prod_i\widetilde L_i(\mathbf Y)$ with $\widetilde L_i(\mathbf Y)=Y_1+\sum_{j\ge2}\beta_{ij}Y_j$. For $j\ge2$, the specialization $P_j(T)=\widetilde F(T,0,\dots,1,\dots,0)=c\prod_i(T+\beta_{ij})$ has height at most $H_{\widetilde F}$, so by Gauss's lemma and Landau's inequality $h(\beta_{ij})\le H_{\widetilde F}+\frac12\log(n+1)$. Let $E$ be the splitting field of $\prod_{j\ge2}P_j$ over $K$; the matching of the roots into linear factors is found by testing products. An element of $\Gal(E/K)$ is determined by its permutation of the $n$ factors, so $[E:K]\le n!$.

\emph{Primitive element.} If $d_E=1$ (that is, $E=K=\Q$), take $\theta=1$ (with $h(\theta)=0$ and $\log|D_E|=0$). Suppose $d_E\ge2$. Let $\gamma_1,\dots,\gamma_N$ ($N\le(m-1)n+1$) be the $\beta_{ij}$ together with $\theta_K$, and let $a_\nu$ be the leading coefficient of the minimal polynomial of $\gamma_\nu$ over $\Z$. The $\gamma_\nu$ generate $E$ over $\Q$, so two distinct embeddings $\sigma\ne\tau$ of $E$ into $\C$ differ on some $\gamma_\nu$, and $\sigma(\theta)=\tau(\theta)$ is a nontrivial linear condition on the vector $(c_\nu)$ in $\theta=\sum_\nu c_\nu a_\nu\gamma_\nu$. Among the $d_E^{2N}$ vectors with $c_\nu\in\{0,\dots,d_E^2-1\}$, each condition holds for at most $d_E^{2(N-1)}$, and there are $\binom{d_E}{2}<d_E^2$ pairs $\{\sigma,\tau\}$; so some vector gives $\theta\in\cO_E$ with $d_E$ distinct conjugates, that is, $E=\Q(\theta)$.

\emph{Discriminant and linear-form heights.} Because each $a_\nu\gamma_\nu$ is an algebraic integer, only archimedean places contribute to $h(\theta)$; at each of them $\log^+|\theta|_w\le\log(Nd_E^2)+\max_\nu\bigl(\log a_\nu+\log^+|\gamma_\nu|_w\bigr)$, where both $\log a_\nu$ and $\log^+|\gamma_\nu|_w$ are at most $d_Eh(\gamma_\nu)$. Averaging over the places with weights $\varepsilon_w/d_E$ gives $h(\theta)\le\log(Nd_E^2)+2d_E\max_\nu h(\gamma_\nu)$, and Hadamard's inequality on a Vandermonde matrix gives $\log|D_E|\le d_E\log d_E+2d_E(d_E-1)h(\theta)$. Finally $L_i=(\Gamma^{-1})^{\mathsf T}\widetilde L_i$, and Proposition~\ref{prop:heights}(2) bounds $H(L)$.
\end{proof}

\section{The effective Subspace Theorem of~\texorpdfstring{\cite{Alpoge2026}}{Alp\"oge and collaborator}}\label{app:lean}

Theorem~\ref{thm:alpoge} transcribes the Lean statement below, from the file \texttt{EffectiveSubspace.lean} in the archive \texttt{statements\_only.tar.gz} of~\cite{Alpoge2026}. We quote the version of 7 December 2026; the archive and the file have the following hashes:
{\small\[
\begin{array}{ll}
\text{SHA-256 of the archive:} & \texttt{8320c39d8c43ba74d4ba5d3b2e3bb87a6340764d1c2e5d923d3f99f848636796},\\
\text{MD5 of the file:} & \texttt{c6152b8b814de95b15fed3e0cd50373b}.
\end{array}
\]}
In that file, as shown by the definitions below, \texttt{affineHeight x} is the projective height $h(\bx)=\frac1d\log H_K(\bx)$ of Section~\ref{sec:heights} (no coordinate $1$ is prepended), while \texttt{formHeight l} prepends $1$ and is $h(1,\mathbf l)$. Likewise \texttt{listHeight L} is $H(L)$, \texttt{leftHandSide} is $\Pi(\bx)$, \texttt{Frames} states that the chosen forms are linearly independent at each infinite place and at each place of $T$, and \texttt{singleBound} is $C_{\mathrm{sub}}$. The infinite places carry the exponent \texttt{w.mult}, which is our $\varepsilon_w$. In \texttt{exists\_hyperplane\_of\_singleBound} the parameter \texttt{n} is our $t$; it enters \texttt{singleBound} as its last argument, which that definition calls \texttt{t} (its first argument, called \texttt{n} there, is our $r$). Long lines are wrapped for printing.
\begin{Verbatim}[fontsize=\scriptsize,breaklines=true,breakanywhere=true]
def infiniteNorm (w : InfinitePlace K) (x : Fin n → K) : ℝ := ⨆ i : Fin n, w (x i)
def finiteNorm (v : FinitePlace K) (x : Fin n → K) : ℝ := ⨆ i : Fin n, v (x i)
def relativeLogHeight (x : Fin n → K) : ℝ :=
  (∏ w : InfinitePlace K, infiniteNorm w x ^ w.mult) * ∏ᶠ v : FinitePlace K, finiteNorm v x
def affineHeight (x : Fin n → K) : ℝ := Real.log (relativeLogHeight x) / (Module.finrank ℚ K : ℝ)
def formHeight (l : Fin n → K) : ℝ := affineHeight (Fin.cons 1 l : Fin (n + 1) → K)
def listHeight {R : ℕ} (L : Fin R → Fin n → K) : ℝ := ⨆ r : Fin R, formHeight (L r)
def leftHandSide {R : ℕ} (L : Fin R → Fin n → K) (T : Finset (FinitePlace K))
    (fI : InfinitePlace K → Fin n → Fin R) (fF : FinitePlace K → Fin n → Fin R) (x : Fin n → K) : ℝ :=
  (∏ w : InfinitePlace K, ∏ i : Fin n, (w (L (fI w i) ⬝ᵥ x) / infiniteNorm w x) ^ w.mult) *
    ∏ v ∈ T, ∏ i : Fin n, v (L (fF v i) ⬝ᵥ x) / finiteNorm v x
def Frames {R : ℕ} (L : Fin R → Fin n → K) (T : Finset (FinitePlace K))
    (fI : InfinitePlace K → Fin n → Fin R) (fF : FinitePlace K → Fin n → Fin R) : Prop :=
  (∀ w, LinearIndependent K fun i => L (fI w i)) ∧ ∀ v ∈ T, LinearIndependent K fun i => L (fF v i)

def singleBound (n R d t : ℕ) : ℕ :=
  2 ^ ((16 * (n + R + 1)) ^ (3 * n + 70)
    * ((d + 1) ^ 7 * (t + 1) ^ 6 * (Nat.log 2 ((d + 1) * (t + 1)) + 1) ^ 7))
def exists_hyperplane_of_singleBound : Prop := ∀ (r R n : ℕ) (K : Type) [Field K] [NumberField K]
    (L : Fin R → Fin r → K) (T : Finset (FinitePlace K)) (fI : InfinitePlace K → Fin r → Fin R)
    (fF : FinitePlace K → Fin r → Fin R) (hr : 2 ≤ r) (hF : Frames L T fI fF) (x : Fin r → K)
    (hx : x ≠ 0)
    (hle : leftHandSide L T fI fF x ≤ Real.exp (-(r + 1 / ((n : ℝ) + 1)) * finrank ℚ K * affineHeight x))
    (hlt : singleBound r R (finrank ℚ K) n * (1 + listHeight L + Real.log |(discr K : ℝ)| +
        ∑ v ∈ T, Real.log (Ideal.absNorm v.maximalIdeal.asIdeal)) < affineHeight x),
    ∃ y : Fin r → K, y ≠ 0 ∧ y ⬝ᵥ x = 0 ∧ affineHeight y ≤ 4 ^ r * (r + 1) ^ 2 * (1 + listHeight L)
\end{Verbatim}

The effective theorem on cosets in algebraic groups cited in Section~\ref{subsec:method} and Remark~\ref{rem:sunit-history} appears in \texttt{EffectiveFaltingsCosets.lean} of the same archive (\texttt{CosetsUniform} and \texttt{CosetListWith}, for commutative groups with logarithmic forms, which include tori, with \texttt{boundaryCount} playing the role of $Q_S$ and Ackermann-type constants).

\end{document}